\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hypertexnames=false,hidelinks]{hyperref}
\hypersetup{pdftitle={The critical length of multipartite complex separable states},
  pdfauthor={Qian Peng and Peiwei Wu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\tr}{tr}

\title{The critical length of multipartite\\complex separable states}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}.}
  \and Peiwei Wu}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
For a complex system with $k\ge2$ parties of dimensions $d_i\ge2$,
mixtures of at most $m$ pure product states have nonempty interior
in the trace-one Hermitian space exactly when $m\ge\ceil{D^2/s}$.
Here $D=\prod_i d_i$ and $s=1+2\sum_i(d_i-1)$. This proves the
critical length conjecture of Chen and \DJ{}okovi\'c.
For every positive integer $m$ the real dimension of this set is
$\min\{ms,D^2\}-1$, except for two parties of dimensions $2,L$
at $m=2L-1$, where it is one less.
Complexification reduces the problem to computing tangent spans
on a Segre variety with two copies of each factor. A coordinate
split may leave redundant columns in one block of the tangent
matrix and too few in another. The first variation maps relations
in one block to missing directions in another. Counting pairs of
relations and annihilating forms in opposite orders gives tests for
spanning and independence. Exact modular ranks settle the remaining
cases. For a qubit coupled to an $L$-dimensional system we
also determine the largest operator norm ball about the maximally
mixed state on which the length is at most $2L$. The largest typical
signed Hermitian rank in these dimensions is $3L$ for even $L$ and
$3L-1$ for odd $L$.
\end{abstract}

\section{Introduction}\label{sec:length}

How many pure product states must we allow in a mixture for the
resulting set to have interior? On $\mathcal H=\bigotimes_{i=1}^k\CC^{d_i}$
a pure product state is the projector $vv^*$ of a unit product vector.
In the real affine space $\mathcal A$ of trace-one Hermitian operators
on $\mathcal H$, let $\mathcal S_m$ consist of convex combinations of
at most $m$ such projectors. The \emph{length} of a separable state
is the least $m$ for which it belongs to $\mathcal S_m$. The
\emph{critical length} is the least $m$ for which $\mathcal S_m$
has interior in $\mathcal A$.

\begin{theorem}\label{thm:main}
Let $k\ge 2$ and let $d_1,\ldots,d_k$ be integers at least two. Set
\[
 D=\prod_{i=1}^k d_i,\qquad s=1+2\sum_{i=1}^k(d_i-1),
 \qquad r=\ceil{\frac{D^2}{s}}.
\]
For every positive integer $m$, the set $\mathcal S_m$ has nonempty
interior in $\mathcal A$ if and only if $m\ge r$. More precisely,
\[
 \dim_{\RR}\mathcal S_m=\min\{ms,D^2\}-1-\epsilon_m .
\]
Here $\epsilon_m=1$ if the list of dimensions is $(2,L)$ up to
permutation and $m=2L-1$, and $\epsilon_m=0$ otherwise.
\end{theorem}

The count behind the theorem assigns $s-1$ real parameters to each
projector and $m-1$ to the weights. For two qubits and a qutrit,
sixteen terms give $16\cdot8+15=143$ parameters, exactly
$\dim_{\RR}\mathcal A$. At a suitable mixture all these variations
are independent. If, however, we restrict the points in one of the two
complexified qutrit factors to the union of a line and a
complementary plane, we lose at least two directions. For the best
split, moving one point restores both.

For two qubits alone the loss is intrinsic. Three terms give
fourteen parameters but only thirteen dimensions. Every such
mixture has zero determinant, as does its partial transpose.
Section~\ref{sec:defect} identifies the two independent normals
in every exceptional format.

The assertion about interior proves Conjecture~3.4 of Chen and
\DJ{}okovi\'c~\cite{CD} (Conjecture~7 in the preprint).
Lockhart~\cite[Theorem~3(b)]{Lockhart} showed that mixtures of pure
product states with fewer than $r$ terms form a set of measure zero.
Chen and \DJ{}okovi\'c proved the upper bound $ms-1$
in \cite[Theorem~8]{CDdim}. They subsequently formulated a Jacobian
criterion and proved the threshold for $2\times L$
in \cite[Theorem~5.1]{CD}. Of the sixteen formats they listed
after the conjecture, seven occur among the fourteen direct
filling calculations in Section~\ref{sec:finite}.

The theorem also determines all secant dimensions of Segre
products of at least four positive-dimensional
projective spaces in which each size occurs with even multiplicity.
For equal sizes it answers Question~6.4 of Abo, Ottaviani and
Peterson~\cite{AOP} for an even number of factors. It also settles
the doubled formats in their Question~6.6. For a common vector
size $a$, their Theorem~5.2 gives independence up to the largest
multiple of $a$ at most $\floor{D^2/s}$ and filling from the next
multiple on. Between these multiples, rounding the number of
points per coordinate line can prevent a split from attaining the
expected dimension.

Their Proposition~4.7 gives the exceptional family
$(2,2,L,L)$, including the defect one order below filling.
Catalisano, Geramita and
Gimigliano~\cite[Theorem~4.1]{CGG} cover all-binary products with
at least six factors. For four equal factors of sizes $3$ through
$11$, Gesmundo~\cite[Theorem~6.2]{Gesmundo} obtained the expected
dimensions apart from two undecided orders.

The randomized tests of Vannieuwenhoven, Vandebril and
Meerbergen~\cite[Section~4.4]{VVM} cover both undecided orders
and all balanced formats of expected generic rank at most $55$,
including our fourteen direct filling cases. For ambient vector
dimension at most $15000$, Chiantini, Ottaviani and
Vannieuwenhoven~\cite[Theorem~1.1]{COV} prove generic identifiability
up to order $r-1$ outside their listed exceptions. This implies
independence in all twenty-nine formats checked below at the lower
order. We give independent certificates for the finite cases and
treat the unbounded ranges without a classification.

Knowing when $\mathcal S_m$ first has interior leaves open both
the maximum length of a separable state and the position of the
maximally mixed state relative to the boundary of $\mathcal S_r$.
For $(2,L)$ we settle the second question at the critical length
$2L$ by finding the largest operator norm ball about $I_D/D$.
This proves \cite[Conjecture~3.6]{CD} in these dimensions.
Section~\ref{sec:typical} shows how to adapt a decomposition for
signed sums to obtain two positive block matrices of rank $L$.

\subsection{The two critical orders}\label{sec:roadmap}

Allowing the positive weights to vary freely restores one parameter
and takes us to the cone of mixtures. On complexifying,
each local vector and its conjugate become independent variables,
so the Jacobian columns of one term span an affine tangent to the
Segre variety of vector sizes $(d_1,d_1,\ldots,d_k,d_k)$
(Section~\ref{sec:cone}). We need to prove spanning at $r$
and, when $s\nmid D^2$, independence at $r-1$, subject to the
stated defect.

For two qubits and a qutrit the doubled format is $(2,2,2,2,3,3)$.
The sixteen terms give a square tangent matrix of size
$144\times144$. Suppose we split one size-three factor into a line
and a plane, placing $p$ points on the line and $16-p$ on the plane.
At each point the three columns varying this factor contribute one
column to the line and two to the plane. The other six columns
stay in the block containing the point. Hence the rank is at most
\[
       \min(48,16+6p)+\min(96,32+6(16-p)).
\]
The line can fill only if $p\ge6$ and the plane only if $p\le5$.
Even the best allocation, $p=5$, leaves the line two columns short
($46$ columns for $48$ rows) and the plane with two to spare
($98$ for $96$).

To see how a relation in the plane can supply a missing direction
on the line, let $J$ be the split matrix and $V$ its derivative
as one point moves off the plane. The first-order contribution of
a relation $\kappa$ is its image under the map
\[
      \ker J\longrightarrow\coker J,\qquad
      \kappa\longmapsto V\kappa+\operatorname{im}J .
\]
Section~\ref{sec:example} gives an explicit motion for which this
map is an isomorphism of two-dimensional spaces. Thus
both missing directions on the line come from relations in the plane.

In general the same velocities must work for all the blocks at
once. At the filling order we ask which forms could annihilate
the image of the first variation. One order lower we ask which
relations could remain in its kernel. Both questions lead to the
pairing~\eqref{eq:pairing}. A form for which the pairing has small
rank imposes few conditions on the velocities. To bound the dimension
of the family of such forms, we move a simple point shared by two
blocks and differentiate a relation along this motion.

The choice of split depends on the second largest physical
dimension $x$, with ties allowed. If we split a factor into at
least three coordinate lines, the first two blocks
share the simple points supplied by the third. A binary factor
has only two lines, so for odd counts we split two such factors
together.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Sections & Question & Method\\
\midrule
\ref{sec:tools}--\ref{sec:relations} & First variation &
Bounds on families of forms of low pairing rank\\
\ref{sec:independence}--\ref{sec:nonbinary} & Filling for $x\ge3$ &
Interpolation in blocks of sizes two and three\\
\ref{sec:binary} & Filling for $x=2$ &
Equal rows or a square of binary factors\\
\ref{sec:lower} & Independence at $r-1$ &
Dual count, contact and the $(2,L)$ defect\\
\ref{sec:finite} & Remaining formats &
Modular ranks and proof of Theorem~\ref{thm:main}\\
\ref{sec:typical} & Exact lengths and ranks &
Translation, inertia and block decompositions\\
\bottomrule
\end{tabular}
\end{center}

Jeddi~\cite{Jeddi} uses a related first-order specialization for
Segre--Veronese embeddings of bidegree $(1,2)$. There the same
vector occupies both quadratic slots. In our doubled format the
two copies vary independently.

\subsection{From mixtures to tangent spaces}\label{sec:cone}

We now justify the passage from mixtures to tangents. In each local
vector we scale a nonzero coordinate to one and write the others as
$x+iy$ with $x,y$ real. A positive weight absorbs the normalization
factors in the product of the local outer products, leaving $s$ real
parameters per term. Sums of $m$ terms in these finitely many charts
cover the positive cone over $\mathcal S_m$ minus its vertex, since
we can split a weight to lengthen a shorter sum. On the positive
trace half-space the coordinates $(\tr H,H/\tr H)$ identify the
punctured cone with $(0,\infty)\times\mathcal S_m$. Thus the cone
has interior exactly when its trace-one slice does.

We use real semialgebraic dimension, equivalently the largest number
of coordinates onto which a projection has interior. The chart images
are semialgebraic by the Tarski--Seidenberg theorem. Their dimension
equals the largest real Jacobian rank. In one direction, an invertible
minor gives interior in the corresponding projection by the inverse
function theorem. Conversely, a projection with interior contains
a tuple algebraically independent over $\QQ$. At a preimage the
projected Jacobian has full row rank, by the derivation rule of
Section~\ref{sec:labels} applied to the polynomial chart map in
rational Hermitian coordinates. This argument works for a finite union of
charts. Since trace normalization removes one dimension, a cone rank
of $R$ at general parameters gives dimension $R-1$ in $\mathcal A$.
In particular $ms<D^2$ precludes interior.

Every complex matrix is uniquely $A+iB$ with $A,B$ Hermitian. Thus
complexifying the Hermitian target gives the whole matrix space.
In each chart the complexified change of coordinates
\[
     (x,y)\longmapsto (x+iy,x-iy)
\]
is invertible. The two local vectors in the outer product now vary
independently. Regrouping the axes gives a product of vector spaces
of sizes
\[
                  (d_1,d_1,\ldots,d_k,d_k).
\]
We call this list the doubled format. At weights one the weight
derivative is the product tensor itself. The other derivatives replace
one factor by a non-leading coordinate vector. Together these columns
span the affine cone tangent to the Segre variety, equivalently the
sum of the spaces obtained by varying one whole factor at a time.
The latter description also works off the chosen chart.

Write $R_m$ for the dimension of the sum of $m$ general affine
tangents in this format. Specializations outside a chart give valid
lower bounds. Indeed the whole-factor columns are polynomial, so a
nonzero minor and nonzero leading coordinates can be required
simultaneously, and rescaling the vectors preserves the tangents.
Nonzero weights merely rescale the partial derivative columns.

To recover the real dimension we set the weights to one
\emph{after} differentiation, so that the weight columns remain.
The complex changes of coordinates preserve rank. Hence some
$R_m$-minor of the original real Jacobian is a nonzero polynomial
in the chart coordinates. Such a polynomial cannot vanish on a real
open box, by the one-variable assertion applied successively. All
larger minors vanish identically. Consequently
\[
                     \dim_{\RR}\mathcal S_m=R_m-1 .
\]
Over $\CC$ the same number is the projective dimension of the closure
of the $m$-term sums. Indeed, the derivation rule identifies the
transcendence degree of the coordinate functions with their generic
Jacobian rank.

It suffices to span at $r$ and, when $s\nmid D^2$, to prove
independence at $p=\floor{D^2/s}$, apart from the stated exception.
Taking subsets gives all smaller orders and adding points preserves
spanning. In the exceptional family we also compute $R_p$ and prove
independence at $p-1$.

\section{Interpolation and parameter counts}\label{sec:tools}

A linear form annihilates a tangent space if it vanishes at the
point together with all its first derivatives. Thus the rank
questions of Section~\ref{sec:cone} are interpolation problems.
Splitting a factor into coordinate lines gives one such problem
on a smaller product for each line. The first variation tells us
how much rank we can recover when the conditions are unevenly
distributed among the lines.

Let $X$ be a product of projective spaces with vector sizes $n_i$,
embedded by the Segre map in $\PP(W)$. Put
\[
              M=\dim W=\prod_i n_i,\qquad h=\sum_i(n_i-1).
\]
On a standard chart write $x(z)$ for the product vector, $z$ for its
$h$ coordinates and $Dx(z)$ for the matrix of its partials. The point
and partials form a basis of the affine tangent $T(z)$ of dimension
$h+1$, as is seen by changing bases to put the factors at their first
coordinate vectors. We use a label $i$ also for its chart point.
A linear form $f\in W^*$ is a polynomial of degree one in each
homogeneous group. Write $f(i)=f(x(i))$ and $df(i)=f\,Dx(i)$.
A simple point imposes $f(i)=0$. A double point imposes also
$df(i)=0$, and is then called singular for $f$. We say $p$ tangents
are independent if their sum has dimension $p(h+1)$.

\subsection{General labels and dependent forms}\label{sec:labels}

We often need a single configuration of points to satisfy several
rank bounds. It suffices to prove the lower bounds separately on
the same product of chart spaces, since a finite product of nonzero
minors is nonzero. We may take the chart coordinates algebraically
independent over $\QQ$ or over the finitely generated field of
constants already fixed. This allows us to test every subset of a
finite list at once. Since product vectors span $W$, a general
simple point enlarges any fixed proper span by one. Once the double
points are fixed, each further general simple point therefore imposes
one condition until the space of forms is zero.

A form or a column relation may itself depend on the labels. To keep
track of this dependence, for a tuple $A$ over a field $H$
of characteristic zero write
\[
                   \delta_H(A)=\trdeg_H H(A).
\]
We count the entries of forms in a fixed basis. Unless a normalization
is specified the scalar is included. With fixed labels understood we
write $\delta(A)$ for the count over their field. We use three
properties of this count.

\begin{enumerate}
\item Concatenating transcendence bases gives the tower rule
$\delta_H(A,B)=\delta_H(A)+\delta_{H(A)}(B)$. A vector in a linear space of
dimension $b$ defined over $H$ contributes at most $b$, by solving
for pivot coordinates. This bound is attained by taking independent
free coordinates. Normalizing one nonzero entry saves one parameter.

\item A zero of a nonzero polynomial on the chart over $H$ contributes
at most $h-1$ parameters. A common zero of two coprime polynomials
contributes at most $h-2$. For the latter bound we choose the last
coordinate direction so that both top homogeneous parts are nonzero
there. Both leading coefficients are then nonzero constants. By
Gauss's lemma the polynomials remain coprime over the fraction field
in the other variables. Clearing denominators in the Euclidean
algorithm puts a nonzero polynomial in those variables in the ideal.
They therefore satisfy an equation, and the last variable is
algebraic over them. A nonzero constant equation gives no point.

\item For a finitely generated extension $E/H$ containing the entries
of $A$, consider all $H$-derivations $\partial:E\to E$. The vectors
$\partial A$ form an $E$-space of dimension $\delta_H(A)$. Indeed,
a maximal algebraically independent subtuple of $A$ extends
to a transcendence basis of $E/H$. On the rational function field the
derivatives of the basis elements are arbitrary. At an algebraic
adjunction with minimal polynomial $P$ the derivative of a root
$\alpha$ must be $-(\partial P)(\alpha)/P'(\alpha)$, where
$\partial P$ acts on coefficients. The denominator is nonzero in
characteristic zero. This value respects the defining polynomial,
so gives the extension by the product and quotient rules. Iteration
proves the dimension assertion. In particular a variation of any
independent point coordinates can be lifted while differentiating all
identities involving dependent forms and relations.
\end{enumerate}

The polynomial factorizations used below respect the groups of
homogeneous variables. For each group both the largest and the smallest
degrees add under multiplication. Thus a factor of a multihomogeneous
polynomial is multihomogeneous, and for the forms here the groups
partition among nonconstant factors. A common divisor on the chart
homogenizes group by group to a common divisor of the original forms,
since the chart degrees add under multiplication and missing degrees
are restored by distinguished coordinates. In particular an irreducible
form involving several groups is coprime on the chart to any independent
form of the same multidegree.

\subsection{Coordinate splitting and first variation}\label{sec:variation}

In a coordinate split we specialize only the new factor, leaving
the labels on $X$ general. We call the copy of $W$ on each
coordinate line a \emph{row}. Varying the split factor supplies a
simple column in every row, whereas the partials on $X$ stay in the
row of their point.

\begin{lemma}[Coordinate splitting]\label{lem:split}
Adjoin a vector factor of size $a$ to $X$ and specialize $p$ points to
its coordinate lines. The row on a line holding $m$ points has rank
$\min(M,p+mh)$ if $m$ general tangents on $X$ are independent.
In particular $p$ general tangents upstairs are independent if
\[
    p+h\ceil{p/a}\le M
    \quad\text{and}\quad
    \ceil{p/a}\ \text{general tangents on }X\text{ are independent}.
\]
\end{lemma}
\begin{proof}
The row containing $m$ points receives their $m(h+1)$ tangent
columns and $p-m$ further simple columns. By independence and the
simple point rule its rank is $\min(M,p+mh)$. An even distribution
puts at most $\ceil{p/a}$ points on each line, so the two stated
conditions give independent columns in every row.
\end{proof}

Suppose a row has more columns than it needs. As the points leave
their coordinate lines, a relation in this row can give a new
direction. To measure the gain at first order, we apply the
derivative of the matrix to the relation and reduce modulo the
original column span.

\begin{lemma}[First variation]\label{lem:variation}
Let $J(\tau)=J+\tau V+O(\tau^2)$ be a polynomial matrix and let $B$
be the map $\ker J\to\coker J$ induced by $V$. Then
\[
 \rank J(\tau)\ \ge\ \rank J+\rank B\quad\text{for general }\tau,
 \qquad
 \rank\begin{pmatrix}J&0\\ V&J\end{pmatrix}=2\rank J+\rank B .
\]
\end{lemma}
\begin{proof}
In bases adapted to the kernel and image of $J$, its only nonzero
block is an initial identity and $B$ is the bottom right block of
$V$. The Schur complement of the initial block of $J(\tau)$ is
$\tau B+O(\tau^2)$. A nonsingular minor of $B$ gives a nonzero
leading coefficient for the corresponding minor of this complement.
This proves the inequality. In the block matrix, eliminating the two
identity blocks leaves precisely $B$, giving the equality.
\end{proof}

For general values of the parameter, surjectivity of $B$ gives
spanning and injectivity gives independence. In either case we need
a single choice of speeds that works for every form or every
relation, even when these depend on the speeds.

Let the $N$ speeds be algebraically independent over the label field.
If a nonzero tuple of forms annihilates the induced map, normalize
one nonzero entry to one, then multiply the tuple by a scalar
independent over the speeds and the normalized tuple. Call the result
$F_*$. If it imposes $R$ independent linear equations on the speeds,
the tower rule gives
\[
 N+1\le\delta(\text{speeds},F_*)\le\delta(F_*)+N-R.
\]
The lower bound counts the speeds and the new scalar, which is now
an entry of $F_*$. For the upper bound we count the tuple first
and then the speeds subject to its equations. Thus
$R\ge\delta(F_*)$ rules out the obstruction. The same argument
applies to a tuple of relations in the kernel. In both cases we
rescale the entire tuple by a single scalar.

\subsection{A bound for filling by tangents}

A form singular at a point annihilates the tangent there. A bound
on the number of tangents needed to span will therefore let us rule
out a factorization by forcing one factor to be singular at too many
general points. We specialize the stationarity argument of Taveira
Blomenhofer and Casarotti~\cite[Lemma~3.2]{BC} to two copies of
the tangent family. Their intersection dimension at step $i-1$ is
$v-a_i$ in the notation below. Summing the distinct deficits gives
the rounding needed in Section~\ref{sec:nonbinary}. Compare
\cite[Corollary~3.5]{BC}.

\begin{lemma}[Filling bound]\label{lem:saturation}
For a Segre variety of ambient vector dimension $N$ and affine tangent
dimension $v$, general tangents span by $\floor{N/v+(v-1)/2}$ points.
\end{lemma}
\begin{proof}
The successive increments $a_i$ of the general span start at $v$
and are nonincreasing, by intersection of a new general tangent with
nested preceding spans. A zero increment means the preceding span
already contains a general point and hence is full. We show that
no increment strictly between $0$ and $v$ can repeat.

Suppose $0<a_i=a_{i+1}<v$. For a general $z$ the nonzero intersection
of $T(z)$ with the span of $i-1$ other general tangents is unchanged
on adding a further general tangent, by equality of dimensions.
Using the enlarged list and deleting a different point shows that
replacing any one of the $i-1$ points leaves this intersection unchanged.
Successive replacements by an independent general list show that
the intersection is a subspace $U(z)$ depending only on $z$. More
explicitly, on a fixed pivot chart its basis in reduced form is rational
in the entries of the lists. Equality for two independent lists makes
each entry a rational function of $z$ alone.

The construction commutes with the product of the general linear
groups on the factors. Thus the span of $U(z)$ over general $z$ is
invariant under that group. Restricting a rational family to a smaller
nonempty open set preserves its span, as is seen by testing linear
forms. The invariant space is nonzero and hence the full tensor space.
Indeed diagonal scalings isolate the basis components of any vector
by polynomial coefficient comparison, and coordinate permutations move
one basis tensor to every other. A fixed general span of $i-1$ tangents
contains $U(z)$ for general $z$, a contradiction.

Until filling, the positive increments below $v$ are therefore distinct.
Their total deficit from $v$ is at most $1+\cdots+(v-1)$. If filling
first occurs at $p$, then $pv\le N+v(v-1)/2$, as claimed.
\end{proof}

\section{Relations in a split with common simple points}\label{sec:relations}

Lemma~\ref{lem:split} gives the rank in each row. When rounding
leaves relations in one row and missing directions in another,
Lemma~\ref{lem:variation} leads us to pair a relation in the first
row with a form annihilating the second. The simple columns shared by
the two rows are useful here. Moving a common point constrains
both the relation and the form.

Adjoin one factor of size $a\ge 3$ to $X$, with $h>0$, and set
\[
 r=\ceil{\frac{aM}{a+h}},\qquad M-r=qh+b,\quad 0\le b<h,
 \qquad c=r-aq .
\]
The ceiling gives $r\le M$ and $ch\ge ab$. Suppose
$\ceil{M/(a+h)}$ general tangents on $X$ are independent.
Since $(M-r)/h\le M/(a+h)$, this covers $q$ tangents, and also
$q+1$ if $b>0$. For $b=0$ we can put $q$ points on every line and
retain just the $a$ whole-factor columns at each remaining point.
Every row fills by Lemma~\ref{lem:split}. For $b>0$ and $c\ge a$
the same argument works with $q+1$ points on each line.

The remaining split is mixed, with $b>0$ and $0<c<a$. We put $q+1$
points on each of $c$ lines, called sources, and $q$ on each of
$d=a-c$ lines, called sinks. With $e=h-b$ the row counts are
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Row type & Lines & Points per line & Columns per row & Rank per row\\
\midrule
Source & $c$ & $q+1$ & $r+(q+1)h=M+e$ & $M$\\
Sink   & $d$ & $q$   & $r+qh=M-b$     & $M-b$\\
\bottomrule
\end{tabular}
\end{center}
Each source thus has $e$ independent relations and each sink an
annihilator of dimension $b$. The identity
\[
                 ce-db=ch-ab=r(a+h)-aM\ge0
\]
shows that there are at least as many relations as missing
directions. To decide whether their images span, we first examine
one source and one sink.

\subsection{The bilinear pairing}

Write $I,J$ for the source and sink labels, of respective sizes $m=q+1$
and $q$. The $t=r-2q-1$ remaining labels $Z$ are simple in both rows.
Assume $t\ge e$. Denote the source relation space by $K$ and the sink
annihilator by $F$. A relation $\kappa\in K$ has the form
\[
 \sum_{i\in I}\bigl(\kappa_i^0x(i)+Dx(i)\kappa_i\bigr)
       +\sum_{z\in J\cup Z}\kappa_z x(z)=0 ,
 \qquad \kappa_i\in\CC^h\quad(i\in I).
\]
Projection onto any $e$ scalar coordinates indexed by $Z$ is an
isomorphism on $K$. Deleting those columns leaves a basis by the
independence hypothesis and the simple point rule. Every nonzero
$f\in F$ satisfies $df(i)\ne 0$ for each $i\in I$, since promoting
one simple label to a double in the sink fills that row.

We now move the source vector at $i$ towards the sink basis vector
with speed $v_i$. The $a$ whole-factor columns remain fixed. Only
the $h$ partials on $X$ acquire a sink component, with coefficient
$\tau v_i$. Evaluating the image of $\kappa$ under the map of
Lemma~\ref{lem:variation} against $f$ gives
\begin{equation}\label{eq:pairing}
                     \sum_{i\in I} v_i\,df(i)\kappa_i .
\end{equation}
Motions towards distinct sinks have separate speeds and add to
first order. Write $\ell(f)$ for the rank of the map $K\to\CC^m$
with entries $df(i)\kappa_i$. This is the number of independent
conditions on the speeds for \eqref{eq:pairing} to vanish on all
of $K$. Applying $f$ to the source relation shows that the entries
sum to zero. In particular, $\ell(f)\le m-1$ even if $e\ge m$.

\subsection{Two bounds for forms of low pairing rank}

The smaller $\ell(f)$ is, the fewer conditions the form imposes
on the speeds. We bound the size of the family of such forms by
studying a second form whose gradient at each source point is
proportional to that of the first.

\begin{lemma}[Two bounds on low ranks]\label{lem:exclusions}
Assume every nonzero form in $F$ is irreducible in homogeneous
coordinates. For $0\ne f\in F$ put $\ell=\ell(f)<e$ and
$u=\delta_{\QQ(I,J,Z)}(f)$, so that $0\le u\le b$. Then
\begin{align}
       \ell<q \quad &\Longrightarrow\quad u\le b-e+\ell ,
                                                    \label{eq:exclusion1}\\
       q>\ell+b-u \quad &\Longrightarrow\quad
                         t\le 2b+\ell-2u .         \label{eq:exclusion2}
\end{align}
\end{lemma}

\begin{proof}
A dependence among the speed equations gives a second form $g$
whose gradient at each source point is a scalar multiple of the
gradient of $f$. We first count the possible $g$, then use the
freedom in these scalars to control the common zeros of $f$ and $g$.

We work over $H=\QQ(I,J)$. For the given $f$ we initially omit
the conditions on $g$ at $Z$ and consider all $g$ vanishing at
$I,J$ with
\begin{equation}\label{eq:jets}
                  dg(i)=\lambda_i\,df(i)\qquad (i\in I).
\end{equation}
The full jets (values and first derivatives) at $I$ and the values
at $J$ are independent, since deleting $e$ of the $t$ columns in
$Z$ leaves a basis. There are $M+e-t$ such jet coordinates.
The allowed data have dimension $m$, one scalar per nonzero gradient
$df(i)$. Thus the space of $g$ has dimension $t-e+m$.

After requiring also $g(Z)=0$, the dimension is exactly $m-\ell$.
The prescribed values and derivatives come from a form precisely
when they kill every column relation, or equivalently when
$\sum_i\lambda_i df(i)\kappa_i=0$ for all $\kappa\in K$.
The form is then unique because the source spans. Also $\lambda$ is
determined by $g$ for fixed $f$. The constant vectors correspond to
multiples of $f$.

For \eqref{eq:exclusion1} the drop in dimension is decisive.
If $\ell<q$, the final space has dimension at least two. Exactly
$(t-e+m)-(m-\ell)=t-e+\ell$ evaluation conditions from $Z$ suffice
to define it. We call the corresponding labels pivots. Row reduction
over the field generated over $H$ by $f$ and these pivots gives a
form independent of $f$ in the final space.
Each of the other $e-\ell$ points lies on two coprime forms in that
space, by irreducibility of $f$. Before choosing $Z$, the conditions
of doubles at $J$ and simples at $I$ allow $t+b$ dimensions for $f$.
The pivot points lie on $f$. Counting in this order gives
\[
  th+u=\delta_H(Z,f)
     \le t+b+t(h-1)-(e-\ell)=th+b-e+\ell .
\]
This proves \eqref{eq:exclusion1} even though the rows share the
labels $Z$.

For \eqref{eq:exclusion2} we exploit the freedom in the multipliers
to force dependent gradients at all but at most $\ell$ shared labels.
The kernel in $K$ of $\kappa\mapsto(df(i)\kappa_i)_{i\in I}$ has
dimension $e-\ell$. At most $\ell$ coordinates on $Z$ vanish
identically on it, since any $e$ such coordinates are independent
on $K$. Over the infinite field $H(Z,f)$ we can choose $\kappa$ in
this kernel avoiding the remaining coordinate hyperplanes. Thus at
most $\ell$ of its $Z$-coefficients vanish.

Among the multipliers for \eqref{eq:jets} with $g(Z)=0$, impose
\begin{equation}\label{eq:multipliers}
            \sum_{i\in I}\lambda_i\,d\phi(i)\kappa_i=0
                           \qquad\text{for every }\phi\in F .
\end{equation}
This adds at most $b-u$ conditions. To see why, we vary $f$ by
derivations fixing $H(Z)$ and write $\phi=\partial f$. The
variations form a space of dimension $u$ in $F$. Differentiating
$df(i)\kappa_i=0$ and summing with the multipliers gives
\[
 \sum_i\lambda_i\,d\phi(i)\kappa_i
       +\sum_i\lambda_i\,df(i)\partial\kappa_i=0 .
\]
The second sum vanishes by applying $g$ to the differentiated relation
at fixed labels. Thus all these variations already satisfy
\eqref{eq:multipliers} for every allowed multiplier.

The remaining dimension is at least $m-\ell-b+u$. The strict
inequality $q>\ell+b-u$ ensures this is at least two, since $m=q+1$.
Constant multipliers satisfy \eqref{eq:multipliers} by applying
$\phi$ to the source relation. For general free coordinates of the
remaining multiplier space over $H(Z,f)$, the corresponding $g$ is
independent of $f$ and contributes at least $m-\ell-b+u$ parameters.

Fix $z\in Z$ and vary just this label in an arbitrary direction
$\partial z$ killed by $df(z)$. The independence of the labels and the
derivation rule in Section~\ref{sec:labels} allow such a variation in
the field containing all current data. Now $\phi=\partial f$ again
belongs to $F$, since differentiating $f(z)=0$ gives
$\phi(z)=-df(z)\partial z=0$. Differentiating the kernel equations,
and applying the current form $g$ to the differentiated relation,
gives
\[
 \begin{aligned}
  \sum_i\lambda_i\,d\phi(i)\kappa_i+
         \sum_i\lambda_i\,df(i)\partial\kappa_i &=0,\\
  \sum_i\lambda_i\,df(i)\partial\kappa_i+
                      \kappa_z\,dg(z)\partial z &=0 .
 \end{aligned}
\]
In the second line we differentiate the vector relation before
pairing with $g$, so no derivative of $g$ occurs. The scalar
coefficient variations disappear because $g$ vanishes at the labels.
By \eqref{eq:multipliers},
$\kappa_z\,dg(z)\partial z=0$. Wherever $\kappa_z\ne0$, the gradient
$dg(z)$ therefore vanishes on $\ker df(z)$, even when $df(z)=0$.
The combined gradient rank is at most one at $t-\ell$ or more labels
of $Z$.

The gradient dependence now bounds $\delta_H(f,g)$. We project the
variation space of $(f,g)$ to the values of $(\partial f,\partial g)$
at $Z$. Differentiating the two vanishing equations there gives the
negatives of the two gradients applied to the label motions. The image
therefore has dimension at most $(t-\ell)+2\ell=t+\ell$. In its
kernel $\partial f$ belongs to $F$ and contributes at most $b$.
When $\partial f=0$ as well, differentiation of \eqref{eq:jets}
puts $\partial g$ in the final space of dimension $m-\ell$.
Thus $\delta_H(f,g)\le t+\ell+b+m-\ell$.
Once $f,g$ are fixed, their coprimality bounds each remaining label
by $h-2$ parameters. Comparing the two orders of counting yields
\[
 th+2u+m-\ell-b
     \le\delta_H(Z,f,g)
     \le t+\ell+b+m-\ell+t(h-2).
\]
This gives \eqref{eq:exclusion2}.
\end{proof}

\subsection{Choosing all speeds at once}

For a fixed source, motions towards distinct sinks use disjoint
sets of speed variables. We can therefore bound the rank of the
full system of equations from below by allowing motion towards
just one sink.

\begin{proposition}[Simultaneous filling]\label{prop:one}
In the mixed split above, assume $t\ge e$, the stated tangent
independence, and irreducibility in each sink. For $1\le u\le b$
put $L_u=\floor{(du-1)/c}$. The $r$ tangents fill if for each such
$u$ both inequalities in at least one of the following rows hold.
\[
 \begin{array}{lll}
  \mathrm{(A)} & L_u<q,       & u>b-e+L_u,\\
  \mathrm{(B)} & q>L_u+b-u,   & t>2b+L_u-2u .
 \end{array}
\]
\end{proposition}
\begin{proof}
One component of a putative annihilator suffices to test all the
sources. Suppose a nonzero tuple of sink forms annihilates the first
variation for algebraically independent speeds. After the common
rescaling of Section~\ref{sec:variation}, let $u$ be the largest
parameter count of a component over all labels. Then $1\le u\le b$
and the tuple contributes at most $du$ parameters.

For a sink attaining this maximum we have $L_u<e$ since $ce\ge db$.
Its form has rank at least $L_u+1$ against each source. A smaller
rank would contradict \eqref{eq:exclusion1} under (A) or
\eqref{eq:exclusion2} under (B). Already the speeds towards this one
sink give at least $L_u+1$ independent equations at each source.
Different sources use disjoint variables, so the full system has
rank at least $c(L_u+1)\ge du$. This excludes the tuple by
Section~\ref{sec:variation}, and Lemma~\ref{lem:variation} gives
filling.
\end{proof}

In particular $q\ge h-1$ and $t\ge 2h-2$ suffice for test (B), since
$L_u\le e-1$ and $u\ge 1$. The counts agree exactly in physical
dimensions $(5,9)$ with $a=5$. Here $M=405$, $h=20$,
$r=81$, $q=16$, $b=4$, $c=1$ and $d=4$. The single source has $16$
relations and the four sinks need $16$ directions. Test (A) gives
rank at least $4u$ for each $1\le u\le4$.

The format $(5,5)$ shows why we count families of forms. A source
has eight independent relations, but the eight entries defining
$\ell$ sum to zero. Each sink form therefore misses some nonzero
relation. Which relation it misses can depend on the form, and the
simultaneous map is surjective.

\section{Independent tangents on smaller products}\label{sec:independence}

Proposition~\ref{prop:one} requires the tangents assigned to a
single row to be independent on the smaller product. Successive
coordinate splits reduce the problem to three factors. A further
split into lines would leave only two factors in each row. By
using blocks of sizes two and three, we retain all three factors
and gain some freedom in distributing the points.

A \emph{fiber} in one factor is the space obtained by varying that
whole vector with the other vectors fixed at a product point.
When a factor is a direct sum of blocks, we place each point in one
block. Its tangent splits into a tangent in its own block and a fiber
in every other block. In any one block the incoming fibers are general
because the points in the other blocks have free vectors in the
unsplit factors. We can therefore prove independence one block at a
time. The separate open conditions hold together by
Section~\ref{sec:labels}.

\subsection{Blocks of sizes two and three}

In both block lemmas the base points of all tangents and fibers
are jointly general. Special positions are used only to exhibit
nonzero minors.

\begin{lemma}[Plane blocks]\label{lem:pair}
In vector sizes $(2,P,Q)$ let $2\le p\le\min(P,Q)$. Then $p$ general
tangents and $t$ general fibers of the first factor are independent if
\begin{equation}\label{eq:pair}
                       p(P+Q)+2t\le 2PQ .
\end{equation}
With $p=0$ one can use up to $PQ$ fibers.
\end{lemma}
\begin{proof}
A diagonal specialization separates the contributions of the
tangents. In a $P\times Q$ array with two coordinates per cell, the
points $(u_i,e_i,e_i)$, $1\le i\le p$, occupy the first $p$ diagonal
cells. We choose the directions $u_i$ in $\CC^2$ pairwise independent.
In the leading $p\times p$ square each diagonal cell receives both
coordinates and each off-diagonal cell receives the two independent
lines indexed by its row and column. The rest of each leading row
and column receives its own line. The total is
$2p^2+p(P+Q-2p)=p(P+Q)$, the full tangent count.

Coordinate fibers fill the untouched $(P-p)\times(Q-p)$ corner.
The remaining quotient consists of $P+Q-2p$ strips of length $p$.
At label $i$ in each strip the quotient is $\CC^2/\langle u_i\rangle$.
We can use all but at most one of these quotient dimensions in
pairs, even when both the number and the length of the strips are odd.

Indeed, let $s_0=P+Q-2p$. If $s_0=0$ the corner suffices.
In a list of $s_0$ consecutive copies of
$1,\ldots,p$, pair successive entries, discarding a final unpaired
entry. Each of the $\floor{ps_0/2}$ pairs has distinct endpoints
since $p\ge2$. Assign to each pair a vector of $s_0$ strip coefficients
so that the vectors incident to any label are independent. General
vectors suffice, as each label occurs at most $s_0$ times.

For a pair $i,j$, use the sum of the two endpoint vectors in the
leading part of \emph{each} fixed factor, and the corresponding
strip coefficients in the two tails. The leading square and the
tail corner vanish in the quotient. At each endpoint the image
of the fiber is its assigned vector multiplied by the quotient
functional with kernel $\langle u_i\rangle$ or $\langle u_j\rangle$.
These two functionals are independent. Thus the two endpoint
coefficients can vary freely, and independence at each label proves
independence of all the fibers. Together with the corner this gives
$(P-p)(Q-p)+\floor{ps_0/2}$ fibers, the largest $t$ allowed by
\eqref{eq:pair}. Smaller counts follow by taking subsets.
For $p=0$ coordinate fibers alone suffice.
\end{proof}

\begin{lemma}[Three-dimensional blocks]\label{lem:triple}
For $L\ge 3$, $p\ge 2$ tangents and $t$ fibers of the first factor in $(3,L,L)$
put $C=\ceil{t/\floor{L/2}}$. Independence holds if
\begin{equation}\label{eq:triple}
                  L-C\ge 3,\qquad 2p\le 3(L-C-1).
\end{equation}
\end{lemma}
\begin{proof}
We reduce to Lemma~\ref{lem:pair} by splitting the middle factor
into planes and possibly one unused line. The $p$ points go on
the planes in groups of $0,2,3$. Every total from $2$ to
$3\floor{L/2}$ is possible, since we can replace a group of three
and a remaining point by two pairs. We distribute the middle vectors
of the $t$ fibers with at most $C$ per plane.

In a plane with $j$ points and $c_0$ assigned fibers reserve $c_0$
distinct last coordinates, one per assigned fiber. For this row test
put all tangent points, including opposite points, on the remaining
$R=L-c_0$ last coordinates. There we need $j$ tangents and $p-j$
plane fibers in $(2,3,R)$. For $j=3$ Lemma~\ref{lem:pair} requires
$2p\le 3(R-1)$, for $j=2$ it requires $2p\le 4R-2$, and for $j=0$
there is room for $3R$ fibers. All follow from \eqref{eq:triple}.

In a reserved coordinate the assigned fiber occupies a line in the
plane tensored with $\CC^3$. Modulo it the $j$ derivatives into that
last coordinate are independent if the $j$ vectors in $\CC^3$ are
independent and their middle vectors avoid the assigned line.
These open conditions can be imposed together with the preceding
test. An unused middle line receives just $p$ general simple vectors
in size $3\times L$. The row tests prove the claim by the common
open set argument.
\end{proof}

\subsection{The last three factors}

In $(x,L,L)$, each point assigned to one plane sends a fiber to
every other plane. Once the total number of points is fixed, this
gives the same capacity $A$ for every plane of the $x$-factor.
For odd $x$ we can reserve a three-dimensional block if the
remaining points do not fit on a single line.

\begin{proposition}\label{prop:triple}
For $3\le x\le L$ put
\[
 S=2L+2x-3,\qquad p=\ceil{\frac{xL^2}{S}},
 \qquad A=\floor{\frac{L^2-p}{L-1}} .
\]
In vector sizes $(x,L,L)$ there are $p$ independent general tangents,
with the following four qualifications. For $x=3$ and
$L\in\{4,6,8,10\}$ the asserted count is $\ceil{3L^2/(2L+5)}$.
\end{proposition}
\begin{proof}
The four reduced counts satisfy \eqref{eq:triple} with $t=0$.
For the other counts a plane with $j$ points in the $x$-factor
receives $p-j$ incoming fibers. Inequality~\eqref{eq:pair} becomes
$2Lj+2(p-j)\le2L^2$, allowing $2\le j\le A$. The following bounds
control the allocation.
\[
 L\le p\le xL/2,\qquad p-1\le (L-1)^2,\qquad
 L-\floor{x/2}\le A\le L .
\]
Indeed $(x-2)L\ge 2x-3$, and the difference of $xL/2$ and $xL^2/S$
is $xL(2x-3)/(2S)\ge 1$. The bound on $p-1$ follows from $x\le L$.
For $A$ use $A=L-\ceil{(p-L)/(L-1)}$ and
$(x-2)L/(2(L-1))\le\floor{x/2}$. Also $A\le L-1$ if $x\ge 4$.

If $p\le\floor{x/2}A+(x\bmod 2)$, we can put between two and $A$
points on each plane and at most one on the remaining line, if any.
The lower limit is possible since $p\ge L\ge 2\floor{x/2}$. A line
with one point receives a matrix tangent of dimension $2L-1$ and
$p-1\le(L-1)^2$ simple points, which fit. An empty line receives
only $p$ simple points.

If this allocation fails and $x$ is odd, we put $A$ points on each
of $(x-3)/2$ planes and reserve a block of size three for the remaining
$P_0$ points. The parameters for Lemma~\ref{lem:triple} are
\[
       P_0=p-(x-3)A/2,\qquad C=\ceil{\frac{p-P_0}{\floor{L/2}}}.
\]
Failure of the plane allocation gives $P_0>A+1$. Thus we need only
check $L-C\ge3$ and $2P_0\le3(L-C-1)$ for this block.

For $3\le x\le23$ and $x\le L<8192$, the routine
\texttt{three\_legs} tests the plane allocation and then, if needed,
the block of size three. Apart from the four reduced cases, only
$(x,L)=(5,12)$ remains. Here $p=24$ and a size-twelve factor splits
into six planes with four points each. Inequality~\eqref{eq:pair}
reads $4(5+12)+2\cdot20\le 2\cdot5\cdot12$.

For $x\ge 24$ use $pS\le xL^2+S$, $S\le 4L$ and $p\ge xL/4$ to get
\[
 \begin{aligned}
 A-\frac{2p}{x}
 &\ge \frac{(x-1)p/x-S/x}{L-1}-1\\
 &\ge \frac{x-1}{4}-\frac{4L}{x(L-1)}-1\ge 4 .
 \end{aligned}
\]
This gives the plane allocation for even $x$. For odd $x$ needing
the triple, $C\le x-3$ since $A\le L-1$. Hence $L-C\ge 3$ and
\[
       2P_0\le 6p/x-4(x-3)
              \le 3L-4(x-3)\le 3(L-C-1).
\]

It remains to take $3\le x\le 23$ and $L\ge 8192$. Division gives
\[
 \frac{xL^2}{S}=\frac{xL}{2}-\frac{x(2x-3)}4
                        +\frac{x(2x-3)^2}{4S}.
\]
The final term is below one, as checked at $L=8192$ for these $x$.
Thus $p<xL/2-x(2x-3)/4+2$. For even $x\ge 6$ this gives
$2p/x\le L-x/2\le A$, and for $x=4$ we have $p=2L-4$.
For $x=3$ the final term is below $1/4$. Rounding separately for
even and odd $L$ gives $p\le\floor{3(L-1)/2}$ as required by
\eqref{eq:triple}. For odd $x\ge 5$ with a triple, again $C\le x-3$.
Using $A\ge L-(x-1)/2$ gives
\[
      2P_0<3L-\frac{x^2+x-11}{2}\le 3(L-x+2)
                     \le 3(L-C-1).
\]
This exhausts the ranges.
\end{proof}

\subsection{Removing additional factors}\label{sec:extra}

We now return to the doubled format and order the physical
dimensions from smallest to largest. Write $L$ for the largest
and $x$ for the second largest, allowing ties. Suppose $x\ge 3$.
After removing one size-$x$ factor, we are left with a product $X$
of sizes $(x,L,L)$ together with the doubled list of all earlier
physical dimensions. Let $B$ be the product of the extra sizes and
$w$ the sum of the extra sizes after subtracting one from each.
For the empty list we set $B=1,w=0$. Thus
\[
             M=xBL^2,\qquad h=2L+x+w-3,\qquad s=x+h .
\]

\begin{lemma}\label{lem:peel}
On $X$ there are $\ceil{M/s}$ independent general tangents except
possibly when $B=1$, $x=3$ and $L\in\{4,6,8,10\}$.
\end{lemma}
\begin{proof}
The denominator $s$ stays fixed as we remove the extra factors
one at a time by Lemma~\ref{lem:split}. At a step removing size $d$,
let $R,v$ be the product and sum of decremented sizes of the extra
factors that remain after it. Put
\[
         N=xRL^2,\qquad a_0=2L+x-3+v+d .
\]
If the count before this step is at most $\ceil{dN/s}$, the next
count is at most $\ceil{N/s}$ by composition of ceilings. The former
is at most $d\ceil{N/s}$. Thus the dimension test follows from
$a_0\ceil{N/s}\le N$. Since $s\ge a_0+x-1$, it suffices that
\begin{equation}\label{eq:peel}
 A(A+x-1)\le(x-1)N,\qquad A=2L+2x-3+v\ge a_0 .
\end{equation}
Indeed, $\ceil{N/s}\le N/(a_0+x-1)+1$, and \eqref{eq:peel}
bounds the product of this last expression with $a_0$ by $N$.

With no remaining extra factors and $x\ge 5$, divide by $L^2$ and
use $(4-3/x)(5-4/x)\le 20\le x(x-1)$. For $x=3,4$ and $L\ge 9$
the same comparison follows at $L=9$ and then by monotonicity.
On adjoining an extra factor of size $u\le x$, each left factor
in \eqref{eq:peel} increases by $u-1$, a multiplier at most $\sqrt u$
since $A\ge\sqrt u+1$. The right side is multiplied by $u$.
For $x=3,4$ and $x\le L\le 8$, \texttt{three\_legs} checks
$a_0\ceil{N/(a_0+x-1)}\le N$ for each $2\le d\le x$ and each
multiset of at most five remaining sizes from $2$ to $x$. At five
it also checks \eqref{eq:peel}, so the same comparison covers longer
lists. Finally Proposition~\ref{prop:triple} applies to $(x,L,L)$.
In the four reduced cases with $B>1$ we have $w\ge 2$, so $s\ge 2L+5$.
\end{proof}

\section{Filling with at least two nonbinary parties}\label{sec:nonbinary}

For $x\ge3$, Lemma~\ref{lem:peel} gives the independence needed
to split a size-$x$ factor, apart from four small pairs. To apply
Proposition~\ref{prop:one} we must still show that every nonzero
sink form is irreducible. If such a form factored, the two zero
sets would have to cover all the labels. At any double label where
one factor is nonzero, the other must be singular.

We retain $x,L,B,w,M,h,s$ from Section~\ref{sec:extra}, set $a=x$
in Section~\ref{sec:relations} and write $z=M/s$.
Since $r=\ceil{xz}$, we have $z-1/h<(M-r)/h\le z$, whence
\[
            z-1-1/h<q\le z,\qquad t=(x-2)q+c-1 .
\]
Only the mixed case $b>0$ and $0<c<x$ requires the pairing.
We first derive criteria for irreducibility, then check them together
with the numerical conditions of Proposition~\ref{prop:one}.

\subsection{Irreducibility in the sinks}\label{sec:irreducible}

By multihomogeneity, a reducible sink form is a product of two
nonconstant forms on disjoint groups of factors, with ambient
vector dimensions $C$ and $M/C$. Any $C$ projected labels on the
first product span its ambient space, by generality. The first form
therefore vanishes at most $C-1$ times, and together the two forms
cover at most $C+M/C-2$ labels. At least $q-C+1$ double labels
remain where the first form is nonzero. The product rule forces
the second form to be singular at every one of them.

For $B=1$ it therefore suffices to have
\begin{equation}\label{eq:irrpair}
 r>(x+1)L-2,\qquad
 \bigl(r>L^2+x-2\ \text{ or }\ q-x+1\ge L\bigr).
\end{equation}
The first bound excludes separating one $L$-factor. For the split
separating $x$, a bilinear form on $(L,L)$ singular at $L$ general
points is zero. Its contractions with a basis in the first space
all vanish, by the values and the derivatives in the second space.

For $B>1$ take $C\le\sqrt M$. The sum of decremented sizes in the
first product is at most $C-1$, by expanding the product. Thus the
affine tangent dimension $v$ of the complement satisfies
$h+2-C\le v\le h+1$. Whenever $r\le C+M/C-2$ it suffices that
\begin{equation}\label{eq:irrmulti}
           H=h+2-C>0,\qquad
           q-C+2>\frac{M}{CH}+\frac h2 .
\end{equation}
The bound in Lemma~\ref{lem:saturation} is then
$\floor{M/(Cv)+(v-1)/2}\le q-C+1$. Thus the projected tangents at
the required singularities span the complementary tensor space.
The second form annihilates this span and hence vanishes identically.

\subsection{Bounded ranges and a change of split}\label{sec:bounded}

Both the irreducibility criteria and the tests for filling now
involve only integer inequalities. In the bounded ranges the routine
\texttt{single\_ranges} in \texttt{verify.py} calls
\texttt{one\_leg\_check} to compute $r,q,b,c$. Apart from the
immediate cases $b=0$ or $c\ge x$, it checks $t\ge e$,
irreducibility and either (A) or (B) of Proposition~\ref{prop:one}
for each $1\le u\le b$. In \eqref{eq:irrmulti} it suffices to test
the divisors $2\le C\le\sqrt M$ of $M$ that survive the simple
count, since these include every remaining partition product.

For $B=1$, $3\le x\le 10$ and $x\le L<50$, the exact list failing
this test is
\[
 (3,4),\ (3,6),\ (3,7),\ (3,8),\ (3,9),\
 (4,5),\ (4,6),\ (6,7).
\]
For $(B,w)=(4,2),(9,4)$, $3\le x\le 7$ and $x\le L<20$ the list
is empty.

The pair $(6,7)$ illustrates the effect of changing the split.
For a size-six factor we have $q=12$, $b=13$, $c=5$, $d=1$ and
$L_1=0$, so $q=L_1+b-1$ where test (B) requires strict inequality.
Since $r=77$, splitting a size-seven factor instead allows exactly
eleven points on each of seven lines. In $(7,6,6)$ we put
$4,4,3$ points on three planes of the size-seven factor and leave
one line empty. For $j=4,3$ we have
$12j+2(11-j)\le 72$ in \eqref{eq:pair}, and the empty line receives
eleven simple columns. The eleven tangents are therefore independent,
so each of the seven rows has rank
$\min(252,77+11\cdot16)=252$. This settles $(6,7)$ directly by
Lemma~\ref{lem:split}.

Taking the union of the other seven pairs with the qualifications
of Lemma~\ref{lem:peel} adds only $(3,10)$. Those eight physical
pairs are included in Section~\ref{sec:finite}.

\subsection{The unbounded bipartite ranges}

For $B=1$ and $x\ge5$ the single estimate $z\ge h$ will give
test (B) throughout the remaining range. This range consists of
$x\ge11$ and of $5\le x\le10$ with $L\ge50$. The ratio
\[
          \frac zh=\frac{xL^2}{(2L+2x-3)(2L+x-3)}
\]
is nondecreasing in $L$ by division by $L^2$. At $L=x$ its logarithmic
derivative times $x$ is $3-4x/(4x-3)-3x/(3x-3)>0$ for $x\ge 11$.
For fixed $L$ its derivative in $x$ has the sign of
$(2L-3)^2-2x^2$, so a minimum on an interval occurs at an endpoint.
The comparisons at $(x,L)=(11,11),(5,50),(10,50)$ suffice.
Consequently $q\ge h-1$ and $t\ge 2h-2$. Also
$q-x+1\ge 2L-3\ge L$ and
$r\ge x^2L/4>(x+1)L-2$. These give \eqref{eq:irrpair} and test (B).

For $x=3,4$ the remainder in the division by $s$ is more useful
than the ratio $z/h$. For $x=3$ and $L\ge 50$ we have
\[
       r=\ceil{\frac{9L}{2}-\frac{27}{4}+\frac{81}{4(2L+3)}} .
\]
At even $L$ we get $r=9L/2-6$, $q=3L/2-3$ and $c=3$, an immediate
case. At odd $L$ we get
\[
 r=(9L-13)/2,\qquad q=t=(3L-5)/2,\qquad b=(L+13)/2,\qquad c=1 .
\]
For $x=4$ and $L\ge 50$ we have
\[
 r=\ceil{8L-20+\frac{100}{2L+5}}=8L-19,\qquad
 q=2L-5,\quad b=24,\quad c=1 .
\]
In both active cases $d=x-1$, $q,e\ge db$ and $t\ge e$.
Substitution gives $r>(x+1)L-2$ and $q-x+1\ge L$.
Here $L_u=du-1<q$ and
$b-e+du-1\le u-1$ because $e\ge db$ and $u\le b$. Thus test (A)
applies throughout.

\subsection{The unbounded multipartite ranges}

Extra parties increase $M$ multiplicatively while increasing $h$
only additively. Write $B=y^2$ with $y$ the product of the extra
physical dimensions.
Then $2\le w\le 2(y-1)$. Outside the bounded tests for $B>1$ we have
\begin{equation}\label{eq:multilarge}
            h\ge 10,\qquad x\le(h+1)/3,\qquad z\ge 9h/4 .
\end{equation}
For the first two bounds use $L\ge x$ and $w\ge 2$, with $w\ge 4$
if $y\ge 4$. When $y=2,3$ the bounded tests leave only $x\ge 8$
or $L\ge 20$. For the last bound substitute the upper bound for $w$
to obtain
\[
 \frac zh\ge
 \frac{xy^2L^2}{(2L+2x+2y-5)(2L+x+2y-5)} .
\]
The right side increases with $y$ and with $L$ by dividing both
denominator factors by the corresponding variable. Along $L=x$
its logarithmic derivative times $x$ is
$3-4x/(4x+2y-5)-3x/(3x+2y-5)>0$ for $x\ge 3$, $y\ge 2$.
At fixed $L,y$ the derivative in $x$ has the sign of
$(2L+2y-5)^2-2x^2$. It is therefore enough to compare at
\[
        (x,L,y)=(3,3,4),\ (8,8,2),\ (3,20,2),\ (7,20,2).
\]
These four comparisons and the preceding bipartite endpoints are
included in \texttt{single\_ranges}.

Now $q\ge 2h$ and $t\ge 2h$, so test (B) holds and $t\ge e$.
For $h/2+1\le C\le\sqrt M$ the simple count already excludes $C$.
Indeed $C+M/C-2$ decreases up to $\sqrt M$, and
\[
        xz-\frac{M}{h/2+1}
          =\frac{z(x-2)h}{h+2}>\frac h2-1 .
\]
For smaller $C$ we have $H>0$. Since $q>z-1-1/h$, it is enough
for \eqref{eq:irrmulti} to prove
\[
                z\left(1-\frac{s}{CH}\right)>
                          \frac h2+C-1+\frac1h .
\]
At $C=2$, $CH=2h$ and $x/h\le 11/30$, so the left side is at least
$57h/80>h/2+1+1/h$. For $3\le C<h/2+1$ we have
$CH\ge 3(h-1)$, hence $s/(CH)\le 41/81$ using $h\ge 10$.
The left side is at least $10h/9>h+1/h$. This finishes the proof
for $x\ge 3$ subject only to the eight specified direct certificates.

\section{Filling with at most one nonbinary party}\label{sec:binary}

When $x=2$, splitting one binary factor leaves no third row to
supply the shared simple points of Section~\ref{sec:relations}. For
even $r$ we can place equally many points on the two lines.
For odd $r$ we split two binary factors together. The four
rows form a square, and a point contributes columns to its neighbors
but none to the opposite corner. This gives us simple points in a
source row that impose no condition on a neighboring sink.

The physical list consists of $k-1$ twos and $L\ge2$. For $k=2$
the doubled format is $(2,2,L,L)$ and $r=\ceil{4L^2/(2L+1)}=2L$.
Putting $L$ points on each line of the first factor suffices, since
$L$ tangents already fill $(2,L,L)$ by Lemma~\ref{lem:pair}.

For $k\ge3$ we remove two binary factors from the doubled format.
The remaining $X$ has $j=2k-4$ binary factors and two size-$L$
factors. In this section use the local notation
\[
 \begin{gathered}
 M=2^jL^2,\quad h=2L+j-2,\quad s=h+3,\quad z=M/s,\\
 r=\ceil{4z}=4q+w,\qquad 0\le w\le 3 .
 \end{gathered}
\]

\subsection{A line split for even counts and a square for odd counts}

For even $r$ we put $p=r/2$ points on each line of the first
binary factor. Its rows fill if $p$ tangents are independent on
the product of one binary factor with $X$, since
$2p+p(h+1)\ge 2M$. By another application of Lemma~\ref{lem:split}
the required independence follows from
\begin{equation}\label{eq:even}
 p+h\ceil{p/2}\le M,\qquad
 \ceil{p/2}\ \text{independent general tangents on }X.
\end{equation}

For odd $r$ we split both binary factors into coordinate lines.
The diagonal cells $00,11$ serve as sources and the other two as
sinks. We distribute the points as follows.
\[
 \begin{array}{c|cc|cc}
 w&00&11&01&10\\ \hline
 1&q+1&q+1&q-1&q\\
 3&q+2&q+1&q&q
 \end{array}
\]
Each cell receives its own double points, simple points from the
two adjacent cells and no columns from the opposite cell. We will establish
independence on $X$ up to the largest cell count. For an ordered
source and sink let $I,J$ be their label sets of sizes $m,n$.
Let $Z$ be the other sink of size $t$ and $I'$ the other source of
size $m'$. The source excess and signed sink deficit are respectively
\[
            e=m(h+1)+n+t-M,\qquad b=M-n(h+1)-m-m' .
\]
In our applications $e>0$. If $b\le 0$ the sink already fills.
For an active pair, meaning $b>0$, let $K$ be the source relation
space and $F$ the sink annihilator. They have dimensions $e,b$.
The labels of $Z$ occur only in the source row of the pair, and
those of $I'$ only in its sink row.

The first variation on $K$ still gives \eqref{eq:pairing}. At each
point we use the point column, the $h$ partials on $X$ and the two
columns varying a binary factor towards its other basis vector.
We move source points towards both neighboring sinks with separate
speeds. A source relation involves only its own point columns and
$X$ partials, together with incoming simple columns from stationary
sinks. The moving point column contributes a simple value killed by
$f\in F$. The binary columns at a moving source start in sink rows
and hence do not enter a source relation. This leaves precisely the
$X$ partials in the pairing. For surjectivity it suffices to use the
two source kernels, even when a filled sink has relations of its own.

\subsection{Simple points absent from the sink}

The advantage of the square is the freedom to move the labels
in $Z$. In Section~\ref{sec:relations} the motion of a shared
label had to be tangent to the zero set of $f$ for the variation
of the form to remain in $F$. Here the sink imposes no condition
at a label of $Z$, so we can move it in every direction. The
auxiliary form $g$ must then be singular at each such label with
nonzero coefficient in the relation.

Throughout the next lemma we assume that the $m$ general tangents
of the source on $X$ are independent, as required for the row counts
above.

\begin{lemma}[Simple points seen only by the source]\label{lem:private}
For an active pair assume
\begin{equation}\label{eq:private}
                         m\ge t\ge e+b-1 .
\end{equation}
Suppose also that requiring singularity at any specified $\nu$ labels
of $I$ cuts $F$ to dimension $\max(0,b-\nu h)$ through the first
$\nu$ giving zero. Then $\ell(f)=e$ in \eqref{eq:pairing} for every
nonzero $f\in F$.
\end{lemma}
\begin{proof}
A rank drop would give $0\ne f\in F$ and $0\ne\kappa\in K$ with
$df(i)\kappa_i=0$ for every $i\in I$ at independent labels.
Let $a$ count the zero coefficients of $\kappa$ on $Z$ and $\nu$
the labels of $I$ singular for $f$. Since deleting any $e$ columns
of $Z$ leaves a basis, $a<e$. Removing the $a$ columns with zero
coefficient leaves a spanning system with kernel of dimension $e-a$.
The space $F_\nu$ of forms in $F$ singular at the marked labels has
dimension $b-\nu h>0$.

We want a nonzero auxiliary form whose gradients vanish on as many
labels of $I$ as possible. For this we restrict the multipliers to
a subset $S$ of nonsingular labels in $I$ of size
\[
                    |S|=e-a+b-\nu h-1 .
\]
This number lies between $1$ and $m-\nu$ by \eqref{eq:private}.
There is a nonzero multiplier $\lambda$ supported on $S$ annihilating
both lists
\[
 \begin{aligned}
   &(df(i)\kappa'_i)_{i\in S}
                 &&\text{for every shortened relation }\kappa',\\
   &(d\phi(i)\kappa_i)_{i\in S}
                 &&\text{for every }\phi\in F_\nu .
 \end{aligned}
\]
The two linear images have dimensions at most $e-a-1$ and
$b-\nu h-1$, because their respective kernels contain $\kappa$ and
$f$. Their sum has dimension at most $|S|-1$. The first condition
gives a unique $g$ through $I,J$ and the undeleted $Z$ with
$dg(i)=\lambda_i df(i)$ by consistency on relations. It is nonzero
because the support is nonsingular.

We now vary an undeleted $z\in Z$ freely, fixing all other labels.
The derivation rule lifts this variation to the chosen data.
The variation $\phi=\partial f$ belongs to $F_\nu$ since $Z$ imposes
no condition on $F$ and the marked singularities are fixed.
Differentiating $df(i)\kappa_i=0$ and using the second multiplier
condition yields $\sum_i\lambda_i df(i)\partial\kappa_i=0$.
Applying $g$ to the differentiated shortened relation now gives
$\kappa_z\,dg(z)\partial z=0$. As $\kappa_z\ne0$ and $\partial z$
is arbitrary, $g$ is singular at every undeleted point of $Z$.
It is also singular on $I$ outside $S$, giving at least
\[
            t-a+m-|S|=m+t-(e+b-1)+\nu h\ge m
\]
double labels. Any $m$ of these doubles together with the other
retained labels as simples fill the row, by independence of $m$
tangents on $X$ and the excess $e-a$. Thus $g=0$, a contradiction.
\end{proof}

Suppose Lemma~\ref{lem:private} applies to every active pair.
A single nonzero sink component then imposes $e$ independent
equations on the speeds at each source of excess $e$. The total
number of parameters in the tuple of forms is at most the sum of
the positive deficits. By Section~\ref{sec:variation}, surjectivity
follows as soon as the source excesses cover this sum.

\subsection{Four or more physical parties}\label{sec:four}

For both parities we first need enough independent tangents in
each row. We set aside $(k,L)=(4,2),(4,3)$ for
Section~\ref{sec:finite}. In the remaining cases $j\ge 4$ and
$z\ge 2h$, except possibly at $j=4,L=4$. Indeed, the ratio
\[
         \frac zh=\frac{2^jL^2}{(2L+j+1)(2L+j-2)}
\]
increases with $L$ by division by $L^2$. It increases also with $j$,
since doubling exceeds the product of the two denominator multipliers,
each at most $7/6$. The initial comparisons are $j=4,L=5$ and
$j=6,L=2$. At $j=4,L=4$ one has $r=79,q=19,h=10$.
For even $r$, $p\le 2z+1/2$ and $\ceil{p/2}\le z+3/4$, so
$p+h\ceil{p/2}\le (h+2)z+1/2+3h/4\le M$. For odd $r$ we have
$q\ge 2h-1$, including the exceptional comparison.

Both parities therefore require at most $\floor{z+2}$ independent
tangents on $X$. For even $r$ this follows from the bound on
$\ceil{p/2}$, and for odd $r$ from $q<z$ and the largest cell count
$q+2$ in the table. We prove this independence by splitting binary
factors successively until one remains. With $i$ binary factors
still present, $2\le i\le j$, set
\[
       U=2^{j-i+1},\qquad P=\ceil{\frac{\floor{z+2}}{U}} .
\]
The count after the next split is at most $P$, and the preceding
one is at most $2P$. Thus Lemma~\ref{lem:split} works if
$(2L+i-1)P\le 2^{i-1}L^2$. Since the numerator in the ceiling is an
integer,
\[
     P\le\frac{z+2+U-1}{U}
          =\frac{2^{i-1}L^2}{2L+j+1}+1+\frac1U .
\]
Using this bound gives the sufficient inequality
\begin{equation}\label{eq:binarybound}
 (j-i+2)2^{i-1}L^2
   \ge (2L+i-1)(2L+j+1)(1+1/U).
\end{equation}
For fixed $i,L$ both the bound just before clearing denominators
and $(z+2)/U$ decrease with $j$. Thus we may check
\eqref{eq:binarybound} or the larger integer $\ceil{(z+2)/U}$ in
the dimension test at the smallest required $j$.

For $i\ge 5$ use $j=i$ and $L=2$ in \eqref{eq:binarybound}. It
holds at $i=5$ and persists because the left side doubles and the
right side grows by a factor less than two. For fixed $i,j$ it
persists as $L$ grows by division by $L^2$. For $i=2,3,4$ use
$j=4,L=5$ in \eqref{eq:binarybound}. At the smaller values use
$\ceil{(z+2)/U}$ with $(j,L)=(6,2),(4,3),(4,4)$.
The routine \texttt{binary\_ranges} verifies these comparisons.
At $i=2$ the dimension test gives $P\le L$, sufficient for
independence on the final $(2,L,L)$ by \eqref{eq:pair} and taking
subsets. This proves the required independence and settles even $r$
by \eqref{eq:even}.

For odd $r$ it remains to compare excesses and deficits. Both are
determined by the remainder $B_0=M-qs$. Since $r=\ceil{4M/s}$ we
have $0<B_0\le(h+3)/4$ when $w=1$, and
$(h+3)/2<B_0\le 3(h+3)/4$ when $w=3$. Substituting the cell
counts into the formulas for $e$ and $b$ gives
\[
 \begin{array}{c|cc|cc}
     &\multicolumn{2}{c|}{\text{source excesses}}&
       \multicolumn{2}{c}{\text{sink deficits}}\\
 w&00&11&01&10\\ \hline
 1&h-B_0&h-B_0&B_0+h-1&B_0-2\\
 3&2(h+1)-B_0&h+1-B_0&B_0-3&B_0-3
 \end{array}
\]
The excesses are positive. If both deficits are nonnegative their
sum is covered by the excesses since $rs\ge 4M$. The only negative
deficit occurs at $w=1,B_0=1$, when $2(h-1)\ge h$ covers the
positive one. On each active pair
\[
               e+b-1\le 2h-2\le q-1\le t\le m .
\]
For the singularity test at $w=1$, the sink of size $q-1$ needs at
most two promotions to doubles and the sink of size $q$ at most one.
At $w=3$ one suffices. In each case the number of doubles stays at
most the largest cell count. Their independence and the simple point
rule give exactly $\max(0,b-\nu h)$ after $\nu$ promotions.
Lemma~\ref{lem:private} and the speed count prove filling.

\subsection{Two binary parties and one arbitrary party}\label{sec:twoL}

With only three parties there may be too few simple points for
the preceding argument. Here $k=3$, $j=2$, $h=2L$ and $M=4L^2$.
For $2\le L\le16$ we use the direct ranks of
Section~\ref{sec:finite} at $L=2,5,6,7$.
The last three give odd $r$, and at $L=2$ the left side of
\eqref{eq:even} is $5+4\cdot3=17>16$. For all other $L$ in this
interval \texttt{binary\_ranges} verifies even $r$ and,
with $p=r/2$ and $y=\ceil{p/2}$,
\[
     p+hy\le M,\qquad y+(2L-1)\ceil{y/2}\le 2L^2,\qquad
     \ceil{y/2}\le L .
\]
These give \eqref{eq:even} by a further binary split and
Lemma~\ref{lem:pair}.

Let $L\ge 17$. Direct division gives
\[
  r=8L-12+\ceil{\frac{36}{2L+3}}=8L-11,\qquad
  q=h-3,\qquad w=1,\qquad B_0=9 .
\]
Both sources have $m=h-2$ points and excess $e=h-9$. The deficits
are $b_1=h+8$ and $b_2=7$. We have independence through $m$ tangents
on $X$ by a binary split, since
$m+(L-1)(2L-1)\le 2L^2$ and $L-1$ tangents on $(2,L,L)$ are
independent. Promoting two simple points of the first sink, or one
of the second, to doubles therefore fills. No nonzero sink form
can be singular at two labels of a given source.

Here $t=q$ or $q-1$, so $t\ge e$. For the larger deficit, however,
$e+b_1-1=2h-2>q$. Since \eqref{eq:private} no longer rules out
every rank drop, we need to know how many parameters a form loses
when its pairing rank drops.

\begin{lemma}[The two remaining deficits]\label{lem:last}
Fix a source and one of these sinks with deficit $b$. For a nonzero
$f\in F$ of rank $\ell=\ell(f)<e$ let $u$ be its parameter count over
all labels. Then
\begin{equation}\label{eq:last}
           u\le b-(e-\ell),\qquad
           u\le b-2(e-\ell)+3 .
\end{equation}
\end{lemma}
\begin{proof}
The space $F$ is already defined over the field of $I,J,I'$, so we
can count $f$ before the $t$ labels $Z$ of the other sink. Write
$\nu\le1$ for the number of singular labels of $f$ in $I$. As in
Lemma~\ref{lem:exclusions}, we consider forms $g$ through $I,J$
satisfying \eqref{eq:jets}, with zero gradient where $df(i)=0$.
Before imposing $Z$ they have dimension $t-e+m-\nu$, since the jets
at $I$ and values at $J$ are independent. After imposing $Z$ the
space $G$ has dimension $m-\nu-\ell$, by the same relation test
as in Lemma~\ref{lem:exclusions} with the $\nu$ irrelevant multipliers
removed. In particular
\[
                  \dim G\ge m-1-(e-1)=7 .
\]
Evaluation on $Z$ therefore has $t-e+\ell$ pivots. The remaining
$e-\ell$ labels are common zeros of $G$, which is determined by $f$, the fixed
labels and the pivots. Count $f$ first with at most $b$ parameters,
then the pivots with at most $h$ each and the other labels with at
most $h-1$ each. This gives $th+u\le b+th-(e-\ell)$.

For the second estimate, take the greatest common multihomogeneous
factor of a basis of $G$, over the field of the data determining $G$.
If it is nonconstant let $A$ be the product of the vector sizes in
its groups. The complementary space has dimension $M/A\ge 7$.
Thus the factor cannot use both $L$-groups, since that would leave
dimension at most four. If it uses exactly one, then
$A\in\{L,2L,4L\}$. Every nonzero member of $G$ vanishes at the
$m+n+t=6L-9$ general labels of $I,J,Z$. Its factorization could cover
at most
\[
                    A+M/A-2\le 5L-2<6L-9
\]
of them by the simple projection bound. This excludes all three
possibilities. Hence the common factor uses only binary groups and
vanishes on no more than $A-1\le3$ of these labels. A constant common
factor accounts for none.

Away from the common factor the residual equations impose at least
two conditions per point. Indeed after division they have no common
divisor on the chart by homogenization. Fix a nonzero residual
polynomial. If it is constant there are no such points. Otherwise a
linear combination of the residual polynomials can avoid each of its
finitely many irreducible factors simultaneously, by avoiding a finite
union of proper linear subspaces of coefficients. The two coprime
equations give the bound of Section~\ref{sec:labels}. At most three
of the $e-\ell$ residual labels may require only one condition. Thus
$th+u\le b+th-2(e-\ell)+3$, proving \eqref{eq:last}.
\end{proof}

Suppose a nonzero rescaled tuple of sink forms annihilates the
first variation for independent speeds. For a fixed source let
$\ell$ be the largest rank of a nonzero component. We claim the
tuple contributes at most $2\ell$ parameters. For $\ell=e$ this
follows from $b_1+b_2=h+15\le 2e$. For $\ell<e$ we use
Lemma~\ref{lem:last}. If both components are nonzero, the first
bound in \eqref{eq:last} gives $h+15-2(e-\ell)\le 2\ell$.
For a single nonzero component the second gives
$h+8-2(e-\ell)+3\le 2\ell$. Both comparisons use $h\ge34$ and
$e=h-9$.

For the two sources let the maxima be $\ell_1,\ell_2$. The same tuple
therefore contributes at most
$\min(2\ell_1,2\ell_2)\le\ell_1+\ell_2$ parameters, while it imposes
at least $\ell_1+\ell_2$ independent conditions on the speeds.
Section~\ref{sec:variation} excludes this tuple. Lemma~\ref{lem:variation}
proves filling for every $L\ge 17$.

\section{One order below filling}\label{sec:lower}

Sections~\ref{sec:nonbinary} and~\ref{sec:binary} reduce filling to
a finite list of ranks. When $s\mid D^2$ the matrix at filling is
square, so spanning also gives independence. Otherwise removing one
point leaves fewer columns than rows, and we must prove independence
at $p=\floor{D^2/s}=r-1$, apart from the defect in dimensions
$(2,L)$. We now read the pairing of Section~\ref{sec:relations} in
the opposite order. We fix a source relation and count the sink forms
that annihilate its image. This gives a test for injectivity of the
first variation.

\subsection{Reversing the one-factor test}

For $x\ge3$ we use the split of Section~\ref{sec:nonbinary} with
$p$ in place of $r$. Thus $M-p=qh+b$, $0\le b<h$, and $c=p-xq$.
If $c\le0$, an even distribution has at most $\ceil{p/x}$ doubles
per row. This is at most both $q$ and $\ceil{M/s}$, so
Lemmas~\ref{lem:split} and~\ref{lem:peel} give independence outside
the four qualifications of the latter.

Otherwise $q=\floor{M/s}$, since
$M/s\le (M-p)/h<M/s+1/h$ and $q<p/x\le M/s$.
Thus $0<c<x$, $b>0$, and with $d=x-c$, $e=h-b$ we have
$ce-db=ps-xM<0$. The $c$ sources have $q+1$ doubles each and the $d$ sinks
have $q$ each. The pairing and Lemma~\ref{lem:exclusions} of
Section~\ref{sec:relations} apply unchanged when $t=p-2q-1\ge e$,
the smaller tangents are independent and each nonzero sink form is
irreducible. Indeed the two row sizes, the pivot count and the
multiplier count use no inequality between $ce$ and $db$.

\begin{proposition}[Simultaneous independence]\label{prop:dual}
Under these hypotheses put $H_v=\floor{(cv-1)/d}$ for $1\le v\le e$.
The $p$ tangents are independent if for every such $v$ at least
one of the following tests holds.
\[
 \begin{array}{lll}
  \mathrm{(A')} & q\ge e, & H_v<v,\\
  \mathrm{(B')} & q>e-1+H_v, & t>e-1+2H_v .
 \end{array}
\]
\end{proposition}
\begin{proof}
For a source relation $\kappa$ with $v=\delta(\kappa)\ge1$ over the
labels, the number of conditions on the speeds towards one sink is
the rank $\rho$ of
\[
        F\longrightarrow\CC^{q+1},\qquad
        f\longmapsto(df(i)\kappa_i)_{i\in I}.
\]
We claim $\rho>H_v$. Otherwise $\rho\le H_v<b$ since $cv\le ce<db$.
A general $f$ in this kernel contributes $b-\rho$ parameters over
the labels and $\kappa$. Conversely $\kappa$ lies in the kernel
defining $\ell=\ell(f)$, of dimension $e-\ell$. With $u=\delta(f)$
the two counts give
\[
 u\ge b-\rho,\qquad \ell\le e-1,\qquad
 v+b-\rho=\delta(\kappa,f)\le u+e-\ell .
\]
Under (A') we have $\ell<q$, so \eqref{eq:exclusion1} gives
$v\le\rho\le H_v<v$. Under (B') the bounds $\ell\le e-1$ and
$b-u\le\rho\le H_v$ give $q>\ell+b-u$ and $t>\ell+2(b-u)$,
contrary to \eqref{eq:exclusion2}.

If a nonzero tuple of source relations survived the first variation
for independent speeds, the common rescaling of
Section~\ref{sec:variation} would give a largest component count
$v\ge1$. The tuple contributes at most $cv$ parameters. At each
sink the speeds from this component alone give at least $H_v+1$
independent equations. Different sinks use disjoint speeds, so
$d(H_v+1)\ge cv$ excludes the tuple. Lemma~\ref{lem:variation}
then gives independence.
\end{proof}

We apply Proposition~\ref{prop:dual} on the same bounded ranges
as in Section~\ref{sec:bounded}. The routine \texttt{lower\_ranges}
replaces $r$ by $p$ in the irreducibility criteria and (A), (B) by
(A'), (B'). It skips integral $D^2/s$ and includes the four
qualifications of Lemma~\ref{lem:peel} among the exceptions. The
resulting list consists of the cases with $x\ge3$ on the two
independence lists in Section~\ref{sec:finite}, together with
$(3,L)$ for even $36\le L<50$. Section~\ref{sec:pencil} treats
these last pairs together with the larger even values of $L$.

Outside the bounded ranges with $B>1$ or with $B=1$ and $x\ge5$,
the estimates for $z=M/s$ in Section~\ref{sec:nonbinary} give
$q\ge h-1$ and $t=(x-2)q+c-1\ge2h-2$ in the mixed case.
These imply (B') since $H_v\le b-1$. Rounding down also preserves
the irreducibility bounds. For $B=1$, $p\ge x^2L/4-1>(x+1)L-2$ and $q-x+1\ge L$.
For $B>1$ the difference $z(x-2)h/(h+2)$ in the simple count for
large $C$ exceeds $h/2$ by \eqref{eq:multilarge}, absorbing the
rounding loss.

For $B=1$ and $L\ge50$ the division formulas give $p=4(2L-5)$ for
$x=4$ and $p=3(3L-5)/2$ for $x=3$ and odd $L$. Both give $c=0$.
Thus the one infinite family still to consider in this split has
$x=3$ and even $L$.

\subsection{A matrix pencil for \texorpdfstring{$(3,L)$ with even $L$}{(3,L) with even L}}\label{sec:pencil}

For $B=1$, $x=3$ and even $L\ge36$, division gives
\[
 \begin{gathered}
 p=9L/2-7,\qquad q=3L/2-3,\qquad t=q+1,\\
 b=3L/2+7,\qquad e=L/2-7,\qquad c=2,\qquad d=1 .
 \end{gathered}
\]
The local hypotheses hold since $p>4L-2$, $q-2\ge L$ and $t\ge e$.
Here two sources share a single sink. To obtain the $2e$ independent
speed equations needed in the proof of Proposition~\ref{prop:dual},
we must rule out $\rho\le 2e-1$ for each nonzero relation in either
source. At a common zero of two forms with dependent gradients,
some member of their pencil is singular. Its matrix slice has
prescribed left and right kernel vectors, which give the extra
condition in the following lemma.

Write a trilinear form $f$ as $y^{\mathsf T}f_a z$ in vector sizes
$(3,L,L)$, with $f_a$ a matrix linear in $a$.
\begin{lemma}[Contact of two trilinear forms]\label{lem:contact}
Let $0\ne f\in F$ and let $g$ be independent of $f$ and vanish at all
$p$ labels. Over the field of $f,g$, a label at which their two
gradients have combined rank at most one contributes at most $h-3$
parameters, with at most five exceptions among the labels.
\end{lemma}
\begin{proof}
At a point of contact a member of the pencil is singular. To
control its kernels we first show that $\rank f_a\ge3$ for every
projective $a$.

On the space of forms singular at $J$ the slice map at any fixed
$a$ is injective. A form with zero slice descends to a trilinear
form with first factor $\CC^3/\langle a\rangle$. In the quotient
the first coordinates of the $q$ double labels give at least $q-2$
distinct projective directions. Indeed, no three of the original
points are collinear and no three lines through disjoint pairs
concur, by generality. If $a$ is a label direction, only that label
is lost. Otherwise at most two pairs coalesce. For $L$ distinct
directions the corresponding vectors in each of the last two
factors are bases. The diagonal construction of Lemma~\ref{lem:pair}
shows that these tangents fill. The descended form is singular
there, hence zero.

Thus $f_a\ne0$. If $\rank f_a\le2$, then $a$ contributes at most
two parameters and the matrix at most $4L-4$, by taking pivot rows
and columns at its rank. At each double label $(a_i,y_i,z_i)$,
differentiation in the whole first factor gives
$y_i^{\mathsf T}f_a z_i=0$, one condition on that label. These $q$
labels, $a$ and $f_a$ determine $f$ by injectivity. The other $p-q$
labels lie on $f$. The total count for the labels is therefore at
most $2+4L-4+p(h-1)<ph$, a contradiction.

At a common zero with dependent gradients a nontrivial combination
of $f,g$ is singular. Its slice $P$ satisfies
$y^{\mathsf T}P=0$ and $Pz=0$, since the value and all chart
derivatives vanish. We count over the field of $f,g$, allowing the
two coordinates of $a$. If $\rank P\ge2$, the two kernels save at
least four parameters at a cost of at most one for the combination.

Suppose $\rank P=1$. After rescaling, $P=g_a-\lambda f_a$.
A $2\times2$ minor with nonzero quadratic coefficient makes $\lambda$
algebraic over the field with $a$ adjoined. The two kernels now save
only two parameters, but the common value equation
$y^{\mathsf T}f_a z=0$ saves a third. Indeed, restricting a matrix
to a hyperplane on each side lowers its rank by at most two, so
$f_a$ is still nonzero on this product of kernels. On any nonempty
chart of that product its equation costs at least one parameter.

Finally, $P=0$ means $g_a$ is proportional to $f_a$. Four such
labels would give three first vectors forming a basis and a fourth
with all three coefficients nonzero. The images of the basis under
$a\mapsto f_a$ are independent, since no nonzero vector has zero
slice. Comparing coefficients at the fourth vector makes all
three proportionality constants equal, contrary to independence
of $f,g$. This leaves at most three exceptional labels, within the
stated allowance.
\end{proof}

We return to a nonzero relation $\kappa$ in one source. If its rank
$\rho$ on the single sink were at most $2e-1<b$, a general $f$ in
the kernel over the labels and $\kappa$ would satisfy $b-u\le 2e-1$
and $\ell\le e-1$ as in Proposition~\ref{prop:dual}. Thus
$\ell+b-u\le3e-2<q$, so the multiplier argument of
Lemma~\ref{lem:exclusions} gives an independent $g$ vanishing at all
labels, with dependent gradients at no fewer than $t-\ell$ labels
of $Z$.

By Lemma~\ref{lem:contact}, at least $t-\ell-5$ labels of $Z$
contribute at most $h-3$ parameters each, even before adjoining
$I,J$. The others still contribute at most $h-2$ by coprimality.
We therefore save $t-\ell-5$ in the upper bound for
$\delta_{\QQ(I,J)}(Z,f,g)$ in Lemma~\ref{lem:exclusions}, giving
\[
 2t\le 2(b-u)+2\ell+5\le 2(3e-2)+5 .
\]
But $2t=3L-4$ and $2(3e-2)+5=3L-41$. Thus $\rho\ge 2e$ for every
nonzero source relation. A pair of relations has at most $2e$
parameters. Even if only one component is nonzero, the speeds of
that component impose at least $2e$ independent equations. The
common-scale argument of Section~\ref{sec:variation} now gives
injectivity for general speeds.

\subsection{Binary factors at the lower order}

For $x=2$ and $k\ge3$ we return to the product $X$ and the
parameters $j,M,h,s,z$ of Section~\ref{sec:binary}. If $p$ is even,
placing $p/2$ points on each line of the first binary factor gives
$(p/2)s\le2M$ columns per row. Thus the tests in \eqref{eq:even}
with $p/2$ in place of the local variable $p$ now give independence.

For $k=3$ and $L\ge17$ we have $p=8L-12$ and $\ceil{p/4}=2L-3$.
The first test reads $4L-6+2L(2L-3)\le4L^2$, and
Section~\ref{sec:twoL} gives independence on $X$ through $2L-2$.
For $2\le L\le16$ the even split and the three tests at the start
of that subsection leave $(2,2,2)$, $(2,2,4)$ and $(2,2,L)$ with
$8\le L\le16$ to Section~\ref{sec:finite}.

For $k=4$ and $L=2,3$ the orders $28,52$ pass the even test and
subsequent binary splits directly, as checked in
\texttt{lower\_ranges}. At $j=4,L=4$ the even test reads
$39+10\cdot20=239\le256$. For the other even orders with $k\ge4$,
the bounds of Section~\ref{sec:four} on the two counts and the
independence through $\floor{z+2}$ apply since $p\le4z$.

The remaining odd orders have $k\ge4$ and $z\ge2h$. Writing
$p=4q+w$ and $B_0=M-qs$, we use the same cell counts and signed
excesses and deficits as in Section~\ref{sec:binary}. Rounding
down changes the ranges of $B_0$ to
\[
 s/4<B_0<s/2\quad(w=1),\qquad
 3s/4<B_0<s\quad(w=3).
\]
Both deficits are positive. Only sources of positive excess can
contribute to the kernel. If both excesses are nonnegative, their
sum is at most the total deficit since $ps<4M$. A negative excess
can occur only for $w=3$ and $B_0=h+2$. Then the other source has
excess $h$, still at most the total deficit $2(h-1)$.

For each remaining pair $e+b-1\le2h-2\le q-1\le t\le m$.
The same promotions as in Section~\ref{sec:four} suffice, since the
sink of size $q-1$ needs at most two and a sink of size $q$ at most
one. Lemma~\ref{lem:private} excludes any pair of nonzero $\kappa,f$
with $df(i)\kappa_i=0$ for every $i$. Equivalently, for fixed
nonzero $\kappa$ the map on $F$ has rank $b$. A nonzero tuple of
relations would therefore impose at least the total deficit in
speed equations, by restricting at each sink to speeds from one
nonzero source. The common-scale count gives injectivity.

\subsection{The defect in dimensions \texorpdfstring{$(2,L)$}{(2,L)}}\label{sec:defect}

For two parties of sizes $2,L$ we return to the two determinants
of Section~\ref{sec:length}. They correspond to the two matchings
of the binary factors with the two $L$-factors. We give the
specialization of \cite[Proposition~4.7]{AOP} explicitly.

Write $n=L-1\ge1$, so $p=2n+1$. At $p-1=2n$ points an equal
split of the first binary factor gives independence. In each
$(2,L,L)$ row the $n$ tangents are independent by the diagonal
construction and there is room for the $n$ incoming simple columns.

At $2n+1$ general points each pair of sizes $(2,L)$ has $2L-1$
projected points spanning a unique hyperplane. Its bilinear equation
is irreducible, since a product could cover at most $1+(L-1)$
labels. The product of the two hyperplane equations for one pairing
vanishes doubly at every point, so it annihilates all the tangents.
Interchanging the two $L$-factors gives an independent product by
unique factorization. These products are, up to scalars, the two
determinant gradients. Indeed, each flattening has rank $2L-1$, so
its cofactor matrix is the outer product of the two hyperplane
normals up to scale. Thus the codimension is at least two.

To prove equality it suffices to fill after adding two general simple
points. We split one $L$ as $n+1$, placing $2n-1$ doubles and both
simples in the size-$n$ block and two doubles in the line. In the
line the two tangents in $(2,2,L)$ are independent by
Lemma~\ref{lem:pair}. Their $2(L+2)$ dimensions and the $2n-1$
incoming simple points fill the $4L$-dimensional block. The other
block needs $2n-1$ doubles, two simples and two fibers of its size-$n$
factor in $(2,2,n,L)$.
Split the last factor as $n+1$. Put one double and one fiber in
the line and all remaining data in the size-$n$ block.

The line now requires a tangent in $(2,2,n)$, one size-$n$ fiber
and $2n-2$ simples. The fiber meets the tangent only at zero when
its binary product vector lies outside the matrix tangent at the
double label. The dimensions sum to $(n+2)+n+2n-2=4n$.
In $(2,2,n,n)$ we need $2n-2$ doubles, two simples and one fiber
in each $n$-factor. Split the first binary factor equally, putting
one simple and one fiber on each line. Each $(2,n,n)$ row requires
$n-1$ tangents, one fiber and $n$ simples. Put the tangents on the
first $n-1$ diagonal cells as in Lemma~\ref{lem:pair}. Support the
fiber on the last row or column with binary direction distinct from
all the preceding directions. It adds $n$ dimensions, so the simples
fill. This also works for $n=1$ with an empty diagonal list. The
open conditions hold simultaneously by Section~\ref{sec:labels}.
Hence $R_p=4L^2-2=ps-1$, giving the claimed defect.

\section{Finite certificates and conclusion}\label{sec:finite}

The preceding arguments leave fourteen cases of spanning and
twenty-nine of independence. For all fourteen spanning cases and
thirteen independence cases we can exhibit a maximal minor of the
tangent matrix in each format. For the other sixteen we prove
injectivity of the first variation, which involves a smaller
matrix. The tables list physical dimensions and give ranks on the
doubled products before trace normalization.

\subsection{Direct ranks over finite fields}\label{sec:direct}

A minor of an integer matrix that is nonzero modulo a prime remains
nonzero over $\QQ$ and so gives a lower bound on the general rank
over $\CC$. A drop in rank at one specialization or modulo one prime
gives no upper bound. At the filling order $r$, two independent
calculations attain the ambient dimension $D^2$ in every row below.

\begin{center}
\begin{tabular}{@{}lrr@{\qquad\qquad}lrr@{}}
\toprule
Format & $r$ & Rank & Format & $r$ & Rank\\
\midrule
$(3,4)$   & 14 & 144 & $(3,6)$     & 22 & 324\\
$(3,7)$   & 26 & 441 & $(3,8)$     & 31 & 576\\
$(3,9)$   & 35 & 729 & $(3,10)$    & 40 & 900\\
$(4,5)$   & 27 & 400 & $(4,6)$     & 34 & 576\\
$(2,2,2)$ & 10 &  64 & $(2,2,5)$   & 31 & 400\\
$(2,2,6)$ & 39 & 576 & $(2,2,7)$   & 47 & 784\\
$(2,2,2,2)$ & 29 & 256 & $(2,2,2,3)$ & 53 & 576\\
\bottomrule
\end{tabular}
\end{center}

The seeds specify finite lists of integers, so no probability
estimate enters the argument. For the first calculation,
\texttt{witness} in \texttt{verify.py} concatenates two copies of
the physical list. For each format it starts a fresh Python
\texttt{Random} generator with seed $41$. In point order, then factor
order, each vector starts with one and uses successive
\texttt{randrange(1009)} entries for its other coordinates. At each
point the product column is followed by all replacements of one
factor by a non-leading unit vector in increasing factor and coordinate
order. The last tensor index varies fastest. These are the $rs$
chart columns of Section~\ref{sec:cone}. Elimination over $\FF_{1009}$
reduces each column against earlier pivots in increasing row order,
storing the normalized tail of each new pivot.

In the second calculation, \texttt{row\_witness} places equal factors
next to each other, restarts with seed $709$ for each format and
uses \texttt{randrange(1,127)} after the initial one. It computes
product entries by index. A partial in one factor keeps only the
entries having the selected index there and divides them by that
nonzero coordinate. This time the test is independence of the rows
over $\FF_{127}$. The program checks both primes by trial division.

The second elimination appends an identity to the vectors to keep
track of relations. Successive $16$-bit slots of a nonnegative integer
hold residues between $0$ and $127$, with $127$ another representative
of zero. Adding at most $126$ times a pivot leaves each slot at most
$127^2<2^{14}$, so no carry reaches the next slot. Applying
$x\mapsto(x\bmod128)+\floor{x/128}$ twice in each slot preserves
residues modulo $127$ and returns the entries to $[0,127]$. The program
checks the reduction for every possible input, compares the two
eliminations on rectangular examples and replays recovered relations
against the unpacked vectors.

At the lower order $p=\floor{D^2/s}$ the required rank is $ps$.
With the same coordinates as \texttt{row\_witness}, the function
\texttt{lower\_witness} stops after $p$ points and tests the
\emph{columns} for independence over $\FF_{127}$. It attains rank
$ps$ in the following thirteen formats.
\[
 \begin{gathered}
 (3,L)\ (4\le L\le10),\quad (4,5),\quad (4,6),\\
 (2,3,3),\quad(2,3,4),\quad(2,2,2),\quad(2,2,4).
 \end{gathered}
\]

\subsection{Independence by first variation}\label{sec:induced}

In the remaining sixteen formats the split matrix $J$ has a
nontrivial kernel. By Lemma~\ref{lem:variation} it suffices to
prove injectivity of the induced map. The middle columns record
the total dimension of the source relations and the total deficit
of the sinks. In each case the induced rank accounts for every
source relation.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Format & $\dim\ker J$ & $\dim\coker J$ & Induced rank\\
\midrule
$(4,14)$ &21&22&21\\
$(5,7)$  &15&22&15\\
$(5,13)$ &33&34&33\\
$(7,7)$  &25&26&25\\
$(7,8)$  &32&36&32\\
$(7,10)$ &40&42&40\\
$(8,8)$  &35&42&35\\
$(2,2,L)$, $8\le L\le16$ &$4L-18$&$2L+15$&$4L-18$\\
\bottomrule
\end{tabular}
\end{center}

The function \texttt{bridge} uses the split of
Section~\ref{sec:lower} at $p$ points. The unsplit sizes are
$(x,L,L)$ in the first seven rows and $(2,2,L,L)$ in the last.
In the binary square $w=1$ and the cell order is $00,11,01,10$.
For each format the generator starts with seed $202$ and produces
the nonzero chart coordinates over $\FF_{127}$ as in
Section~\ref{sec:direct}, first for the sources and then for the
sinks. Each row contains its own jets and the simple columns from
all other rows in a one-factor split, or from its two neighbors in
a square. Elimination gives bases for the source relations and,
by transposition, the sink annihilators. For each source and then
each sink the program draws one \texttt{randrange(127)} speed per
source point. It evaluates \eqref{eq:pairing} on these bases and
computes the rank by elimination.

To transfer these ranks to characteristic zero, we lift the
coordinates and speeds to integers. Every row block of $J$ has
maximal possible rank modulo $127$, hence the same rank over $\QQ$.
The integer block matrix in Lemma~\ref{lem:variation} can only gain
rank in passing to $\QQ$. Subtracting $2\rank J$ on both sides
therefore preserves the lower bound for the induced rank. Since the
sink rows have independent columns, the source relations exhaust
$\ker J$. The lemma now gives $ps$ independent columns for a
general motion.

\subsection{Two qubits and a qutrit, and checks at the threshold}\label{sec:example}

We can now account for the two missing directions in
Section~\ref{sec:roadmap} by moving one of the plane points. With
seed $113$, the function \texttt{split} places five points on the
line and eleven on the plane. It adds $\tau$ times the line basis
vector to the first plane point in the split factor. Only six columns
change, and the matrix is $J+\tau V$. Over $\FF_{1009}$ the ranks
are
\[
      \rank J=142,\qquad
      \rank\begin{pmatrix}J&0\\ V&J\end{pmatrix}=286 .
\]
The split bound $142$ holds over $\QQ$ as well, so the first rank
is exact there. The induced rank is at least $286-2\cdot142=2$,
which exhausts the cokernel. Thus the motion gives rank $144$ on
the cone and dimension $143$ after trace normalization.

Four further calculations with \texttt{bridge} at order $r$
illustrate surjectivity for both types of split. They are independent
of the certificates at order $p$.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Format & $\dim\ker J$ & $\dim\coker J$ & Induced rank\\
\midrule
$(5,5)$    &16&12&12\\
$(5,7)$    &24&10&10\\
$(5,9)$    &16&16&16\\
$(2,2,17)$ &50&49&49\\
\bottomrule
\end{tabular}
\end{center}
The program also compares the real derivatives with symmetric
differences of quadratic outer products and checks the two
flattening gradients at three terms on two qubits. Its integer
comparisons verify that the bounded ranges leave exactly the
displayed exception lists at both orders. The following command
runs all checks from the directory containing the program using
only the Python standard library.
\begin{center}
\texttt{python3 -I -B -W error verify.py}
\end{center}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
The eight bipartite ranks in Section~\ref{sec:direct} complete
the filling argument of Section~\ref{sec:nonbinary} for $x\ge3$.
The other six complete that of Section~\ref{sec:binary} for $x=2$.
Thus $R_r=D^2$, which also gives independence when $s\mid D^2$.

For $s\nmid D^2$, Section~\ref{sec:lower} and the certificates in
Sections~\ref{sec:direct} and~\ref{sec:induced} give $R_p=ps$,
except in dimensions $(2,L)$. There Section~\ref{sec:defect} gives
$R_p=D^2-2=ps-1$ and $R_{p-1}=(p-1)s$. Taking subsets of independent
tangents and adding points to spanning sets now determines every
$R_m$. The identity $\dim_{\RR}\mathcal S_m=R_m-1$ from
Section~\ref{sec:cone} gives both assertions.
\end{proof}

\section{Exact lengths and Hermitian ranks}\label{sec:typical}

Theorem~\ref{thm:main} tells us when $\mathcal S_m$ first has
interior. Which \emph{exact} lengths occur on open sets? Once
the sums have interior, suppose that allowing one more term
produces no open set of new sums. We shall see that translation
by a single product term then forces the closure of the sums
already obtained to contain every finite sum. The argument also
works for signed coefficients.

Let $L_{\max}$ be the maximum length of a separable state. If we
allow arbitrary real coefficients, the \emph{Hermitian rank} of
$H\in\operatorname{Herm}(\mathcal H)$ is the least number of terms
in a signed sum of pure product states representing $H$. Following
Nie and Yang~\cite[Section~2.3, Problem~7.1]{NY}, we call a rank
typical if its level set has positive Lebesgue measure. We write
$g$ for the least order at which the signed sums are dense in the
whole Hermitian space in the Euclidean topology. This is their
generic Hermitian rank.

\begin{corollary}\label{cor:typical}
The exact lengths attained on nonempty open subsets of $\mathcal A$
are all integers from $r$ to $L_{\max}$. The typical Hermitian ranks
are all integers from $r$ to $g$. For any partition of the parties
into two nonempty groups of dimensions $A,B$,
\[
 \max\{r,D+(A-1)(B-1)\}\le g\le 2r .
\]
In particular for two parties of sizes $2,L$, every rank from
$2L$ through $3L-1$ is typical.
\end{corollary}

The interval property is general, as in Bernardi, Blekherman and
Ottaviani~\cite[Theorem~1.1]{BBO} and Qi, Comon and
Lim~\cite[Lemma~10]{QCL}. For the minimum typical rank and the
factor-two bound compare Blekherman and Teitler~\cite[Theorems~2
and~3]{BT}. Here the dimension formula supplies the lower endpoint
of both intervals, answering the typicality question after (2.15)
of \cite{NY}. The inertia bound shows that this endpoint can differ
from $g$.

\begin{proof}
We treat both intervals at once. Let $C_j$ consist of sums of at
most $j$ terms in either convention, including zero. By projection
these sets are semialgebraic. For such sets positive measure is equivalent to
nonempty interior, and a dense semialgebraic set has null complement.
Indeed, membership is locally constant away from the zero sets of
the finitely many nonzero polynomials in a sign description.
Theorem~\ref{thm:main} gives interior at $r$ in both conventions,
while the parameter bound applies even to signed sums. Thus $r$ is
the first order with interior.

A gap in the interval would force saturation. Suppose $j\ge r$ and
$C_{j+1}\setminus C_j$ has empty interior. For
$U=\operatorname{int}C_j$ and any allowed term $a$, the open set
$U+a$ lies in $\overline{C_j}$, since any part outside the closure
would give an open set in the difference. With
$V=\operatorname{int}\overline{C_j}$ we also have $V+a\subseteq V$.
Indeed, $U$ is dense in $V$ by the sign description, so $V+a$ is
an open subset of $\overline{C_j}$. We may now add any finite sum
to a positive multiple of a fixed element of $V$ and let the
multiple tend to zero. Hence $\overline{C_j}$ contains every allowed
finite sum.

In the positive case $C_j$ is closed by compactness on the trace-one
slice, so $j\ge L_{\max}$. The maximum is finite since linear
dependence eliminates redundant positive terms. Trace normalization
transfers the interval to $\mathcal A$. In the signed case $C_r-C_r$
contains a ball about zero. Scaling gives
$C_{2r}=\operatorname{Herm}(\mathcal H)$, so $j\ge g$ and $g\le2r$.
Conversely, ranks above $g$ form a null set.

For the lower bound on $g$ we use inertia twice. The positive
eigenvalues of a matrix give a lower bound on the number of
positive terms, and the negative eigenvalues of its partial
transpose give one on the number of negative terms. We need both
bounds on the same open set. The following construction attains
the negative eigenvalue count of Johnston~\cite[Theorem~2]{Johnston}.
With the two grouped bases
indexed from zero, let $N=\min(A,B)$ and choose
$0<t_1<\cdots<t_{N-1}<1$. Put
\[
 v_k=\sum_{i+j=k} e_i\otimes e_j,\qquad
 H=\sum_{k=0}^{A+B-2}
       \left(N-\sum_{\nu=1}^{N-1}t_\nu^k\right)v_kv_k^* .
\]
All coefficients are positive. Partial transposition in the second
group sends the entry at $(i,j'),(i',j)$ to $(i,j),(i',j')$.
It can be nonzero only if $i+j'=i'+j$, so the blocks are indexed by
$i-j$. In a block of size
$n$, with first pair $(i_0,j_0)$, the matrix is
\[
 N\mathbf1\mathbf1^{\mathsf T}-
 \sum_{\nu=1}^{N-1}t_\nu^{i_0+j_0}
       u(t_\nu)u(t_\nu)^{\mathsf T},
 \qquad u(t)=(1,t,\ldots,t^{n-1})^{\mathsf T}.
\]
Since $n\le N$, the vectors $\mathbf1=u(1)$ and $u(t_\nu)$ span
the block by Vandermonde independence. The matrix is therefore
negative definite on $\mathbf1^\perp$ and has positive diagonal.
Each of the $A+B-1$ blocks contributes exactly one positive
eigenvalue. This leaves $D-(A+B-1)=(A-1)(B-1)$ negative eigenvalues.

Adding a sufficiently small positive multiple of the identity makes
$H$ positive definite and preserves this count on an open
neighborhood. By inertia, every signed decomposition there needs
at least $D$ positive terms. Partial transposition preserves the
sign of every product term, so the same decomposition needs at
least $(A-1)(B-1)$ negative terms. This open set gives the claimed
lower bound on $g$.
\end{proof}

\subsection{One qubit and one arbitrary factor}

For a qubit coupled to an $L$-dimensional system,
Corollary~\ref{cor:typical} gives $3L-1\le g\le4L$. To improve the
upper bound we shift a diagonal block, which lets us treat the two
Hermitian parts of the off-diagonal block separately. In odd size
a real pencil of Hermitian matrices always has a singular direction,
which saves one term.

\begin{proposition}\label{prop:qubit}
For two parties of dimensions $2,L$ the generic Hermitian rank satisfies
\[
                 3L-1\le g\le 3L .
\]
If $L$ is odd, $g=3L-1$.
\end{proposition}
\begin{proof}
We use the block form
\[
 H=\begin{pmatrix} A&Z\\ Z^*&B\end{pmatrix},
 \qquad Z=P+iQ,\qquad P=P^*,\quad Q=Q^* .
\]
The upper row of a signed product term may have any real nonzero
coefficient $a$ and any complex coefficient $z$, since
\[
 \begin{pmatrix}a&z\\ \bar z&|z|^2/a\end{pmatrix}\otimes uu^*
\]
has the required form. It suffices to realize $A,Z$ in at most
$2L$ terms, or $2L-1$ in odd size up to arbitrarily small error.
The remaining lower diagonal block costs at most $L$ terms by
spectral decomposition.

A phase change on the qubit rotates $P,Q$. For odd $L$ we may
arrange that $P$ is singular, since
$\det(P\cos\theta+Q\sin\theta)$ changes sign under a half-turn
unless it vanishes identically. In an orthonormal eigenbasis of
$P$ retain all vectors in even size and omit one zero eigenvector
$x$ in odd size. Write $W$ for the projection onto the retained
span. In odd size, after an arbitrarily small perturbation of $A$,
we have $x^*Ax\ne0$. Let $\sigma$ be its sign, and take $\sigma=1$
in even size. Then
\[
                        C=\sigma A+TW>0
\]
for all large $T$. In odd size the block on $x^\perp$ has inverse
tending to zero, so the Schur complement tends to $|x^*Ax|$.

On each retained vector use $a=-\sigma T$ and $z$ equal to its
eigenvalue. This realizes $-\sigma TW,P$. The outstanding upper
row is $\sigma C,iQ$. Diagonalizing $C^{-1/2}QC^{-1/2}$ gives
\[
                 C=\sum_{j=1}^L u_j u_j^*,\qquad
                 Q=\sum_{j=1}^L \lambda_j u_j u_j^*
\]
by multiplying its orthonormal eigenvectors by $C^{1/2}$.
Thus $a=\sigma$, $z=i\lambda_j$ give the last $L$ terms of the
upper row. Together with Corollary~\ref{cor:typical} this proves
the bounds. The saving of one term applies in either parity
whenever a rotation makes $P$ singular and some unit vector $x$
in its kernel satisfies $x^*Ax\ne0$.
\end{proof}

Two questions remain in these dimensions. Is the upper bound sharp
in even size? How large a neighborhood of the maximally mixed state
can we cover with positive terms at the critical length?
The proofs in the next two remarks lie outside the formalization of
the numbered results.

\medskip
\noindent\textit{Remark (The even endpoint).}
For even $L$ we have $g=3L$. The preceding proof gives at most
$3L$ terms for \emph{every} Hermitian matrix in even size. For the
reverse inequality we give matching lower bounds on the numbers
of positive and negative terms on the same open set.
On $\CC^2\otimes\CC^2$ let $F$ be the flip
$u\otimes v\mapsto v\otimes u$. Its positive and negative
eigenspaces have dimensions three and one, respectively, and its
partial transpose is $\Omega\Omega^*$ with
$\Omega=e_1\otimes e_1+e_2\otimes e_2$. For $0<\eta<1$,
$F-\eta I_4$ has three positive eigenvalues and its partial
transpose has three negative eigenvalues. Splitting the second
factor into $L/2$ coordinate planes gives a direct sum of $L/2$
such blocks. Both inertia counts persist on an open set, forcing
at least $3L/2$ terms of each sign there. Thus the typical ranks
run from $2L$ to $3L$ in even size and to $3L-1$ in odd size.
The same construction with the flip on $\CC^3\otimes\CC^3$
gives six positive and, after partial transposition, eight negative
eigenvalues. Thus in dimensions $(3,3)$ it gives $g\ge14$, improving
the bound $13$ of Corollary~\ref{cor:typical}.

\medskip
\noindent\textit{Remark (The centre of the length filtration).}
In dimensions $(2,L)$ the largest closed operator norm ball in
$\mathcal A$ centred at $I_{2L}/(2L)$ and contained in
$\mathcal S_{2L}$ has radius
\[
      \frac{1}{2L}
      \begin{cases}
        1/\sqrt{2},&L=2,\\
        1/2,&L\ge3 .
      \end{cases}
\]
In particular this proves Conjecture~3.6 of \cite{CD} (Conjecture~9
in the preprint) for these systems. For separability alone,
Johnston's spectral criterion~\cite[Theorem~1]{JS} already gives
the inclusion for $L\ge3$, since the largest eigenvalue is at
most three times the smallest. For other separable balls see
Gurvits and Barnum~\cite{GB}. For $L=2,3$ every separable state
has length at most $2L$ by \cite[Table~I and Proposition~12]{CDpair}.
For $L\ge4$ we must still show that throughout the ball the
ordinary rank $2L$ can be attained using only pure product terms.
For states of operator Schmidt rank three, Vantalon and
Macris~\cite[Theorem~3.1]{VM} obtain the same conclusion
with the ordinary rank in place of $2L$ and no spectral restriction.
The ball also contains states of operator Schmidt rank four, since
the four blocks of a general Hermitian matrix are linearly independent.

We work before trace normalization, with $H,A,B,Z,P,Q$ as above
and $\|\cdot\|$ the operator norm. Suppose $\|H-I_{2L}\|=\delta<1/2$.
We again separate the two Hermitian parts of the off-diagonal
block. This time both summands must be positive, so we seek
$C,R>0$ satisfying
\[
        C=A-QR^{-1}Q,\qquad R=B-PC^{-1}P .
\]
Indeed these equations give
\[
 H=\begin{pmatrix} C&P\\ P&PC^{-1}P\end{pmatrix}
   +\begin{pmatrix} QR^{-1}Q&iQ\\ -iQ&R\end{pmatrix}.
\]
Each summand is a sum of $L$ positive product terms. The simultaneous
decomposition above for $C,P$ gives qubit vectors $(1,\lambda_j)$
in the first, and that for $R,Q$ gives $(i\lambda_j,1)$ in the
second, with the respective real eigenvalues.

We solve the equations by successive Schur complements, as in
the factorization of positive trigonometric polynomials
\cite[Section~3]{DR}. Consider finite block tridiagonal matrices
with diagonal $A,B,A,B,\ldots$ and successive off-diagonal blocks
$P,Q,P,Q,\ldots$ on both sides. All are bounded below by
$(1-2\delta)I$. To see this, for $|\zeta|=1$ consider
\[
 T(\zeta)=\begin{pmatrix} A&P+\zeta Q\\ P+\bar\zeta Q&B\end{pmatrix},
 \qquad P+\zeta Q=\tfrac{1-i\zeta}{2}Z+\tfrac{1+i\zeta}{2}Z^* .
\]
Both coefficients have modulus at most one. Multiplying $Z$ by the
first coefficient and $Z^*$ in the opposite block by its conjugate
preserves the lower bound $(1-\delta)I$ for $H$, by convexity and
unitary phase changes. The other off-diagonal contribution has norm
at most $\|Z\|\le\delta$. Averaging the resulting quadratic form
over the circle on $\sum_{j\ge0}\zeta^j(u_j,v_j)$ with finite support
gives the tridiagonal form on $u_0,v_0,u_1,v_1,\ldots$ by orthogonality.

Successive Schur complements from the left are
\[
 C_1=A,\qquad R_j=B-PC_j^{-1}P,\qquad C_{j+1}=A-QR_j^{-1}Q .
\]
Each retains the lower bound by minimization over the eliminated
variables. Since $C_2\le C_1$ and inversion reverses order, both
sequences decrease. Their positive definite limits $C,R$ solve
the equations. Compactness on the trace-one slice includes the
boundary $\delta=1/2$ by taking limits along radii.

In fact $T(\zeta)\ge0$ on the circle characterizes sums of positive
product terms whose qubit vectors $(a,b)$ satisfy
$a\bar b\in\RR\cup i\RR$. For necessity, $T(\zeta)$ leaves a term
of the first kind fixed and merely rotates the off-diagonal block
of a term of the second kind by $-i\zeta$. For sufficiency, adding
$\varepsilon I$ gives the uniform lower bound needed in the same
recursion. Letting $\varepsilon$ decrease to zero preserves the
restriction on the vectors and the bound of $2L$ terms by compactness
of the allowed unit product projectors and boundedness of the trace.
In particular every positive definite $H$ of condition number at
most three has length $2L$ after normalization, since multiplication
by $2/(\lambda_{\max}+\lambda_{\min})$ puts it within $1/2$ of $I$.

For $L\ge3$ the radius is sharp even for separability. On a
two-dimensional summand of the second factor take $I_4-tF$, and
on the complement take $(1+t/(L-2))I$. The trace is $2L$, the
distance to the identity is $t$ for $0<t<1$, and partial transposition
gives the eigenvalue $1-2t$.

For $L=2$ write $H=I_4+E$ with $\tr E=0$. For a unit vector $v$
the partial transpose $K$ of $vv^*$ has eigenvalues
$a,\sqrt{ab},b,-\sqrt{ab}$, where $a\ge b$ are the squared Schmidt
coefficients. Thus for $b\le c\le\sqrt{ab}$,
\[
 |\tr(EK)|=|\tr(E(K-cI))|
 \le\|E\|(a-b+2\sqrt{ab})\le\sqrt{2}\,\|E\| .
\]
Here $(a-b)^2+4ab=1$. Hence $\|E\|\le1/\sqrt{2}$ gives positivity
under partial transposition, which suffices for separability in
this size \cite{HHH}, and four terms suffice \cite[Table~I]{CDpair}.
Equality in the estimate is attained for $a-b=2\sqrt{ab}$ by
taking $E$ equal to $-t$ on the two largest eigendirections of $K$
and $t$ on the other two. For $1/\sqrt{2}<t<1$ this gives a positive
definite matrix with a negative partial transpose expectation,
proving sharpness.

\section*{Formalization}
The \href{https://doi.org/10.5281/zenodo.25790024}{Lean~4 archive}
contains proofs of all sixteen numbered results, from
Theorem~\ref{thm:main} and Lemma~\ref{lem:split} through
Proposition~\ref{prop:qubit}. Of the 43 finite tangent ranks in the
physical formats, 36 follow from geometric arguments in Lean and
seven from binary-field certificates lifted to characteristic zero.
The modular checks in \texttt{verify.py} use separate witnesses.
The file \texttt{SCOPE.md} matches each statement to its formal
counterpart and explains where the proofs differ.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework, the proof strategy, and the Lean~4 formalization scope, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript drafting.

\end{document}